\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype,xcolor}
\usepackage[letterpaper,margin=1in,headheight=14pt,headsep=17pt,footskip=28pt]{geometry}
\definecolor{ink}{HTML}{153452}
\definecolor{accent}{HTML}{006C68}
\usepackage[colorlinks=true,allcolors=accent,pdftitle={The exact extremes of binary linear hashing},pdfauthor={Sebastian Ben Daniel}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}{Corollary}[theorem]
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\E}{\mathbb E}
\newcommand{\F}{\mathbb F}

\newcommand{\topic}[1]{\par\medskip\noindent{\bfseries\color{ink}#1}\enspace}
\newcommand{\calP}{\mathcal P}

\newcommand{\dist}{\operatorname{dist}}

\newcommand{\Pois}{\operatorname{Pois}}

\newcommand{\rk}{\operatorname{rank}}

\newcommand{\TV}{\operatorname{TV}}

\newcommand{\Var}{\operatorname{Var}}

\newcommand{\agr}{\operatorname{agr}}
\newcommand{\Law}{\mathcal L}

\newcommand{\one}{\mathbf 1}
\newcommand{\hg}{\operatorname{HG}}
\begin{document}
\thispagestyle{plain}
{\small\sffamily\bfseries\color{accent}21 DECEMBER 2026\par}
\vspace{12pt}
{\fontsize{21}{25}\selectfont\bfseries\color{ink}The exact extremes of binary linear hashing\par}
\vspace{6pt}
{\large\color{ink}Empty buckets, witness isolation and Poisson occupancy\par}
\vspace{6pt}
{\color{ink}Sebastian Ben Daniel\par}{\small\color{ink}Ben-Gurion University of the Negev\quad\texttt{sebastia@post.bgu.ac.il}\par}
\begin{abstract}
How much can one bucket frequency tell us about a random binary linear hash? At every load, the expected number of occupied buckets under binary linear hashing is at most its fully independent value. More generally, we compare the probability generating function of a uniform bucket with its binomial counterpart. Minimal affine dependencies control the gap.

At every fixed positive load, the expected empty fraction determines whether the empirical histogram of one random hash converges to Poisson. Its excess over the binomial prediction, up to a finite-size correction, is comparable to the additive energy and to the expected squared total variation distance. Singletons give the same certificate at fixed loads up to $31/10$, and up to four for unions of independent affine flats, where the deficit can be as small as $\rho^{3/2}$. At each real load above four their expectation can approach the Poisson prediction while \emph{every} hash has a histogram bounded away from Poisson.

For witness isolation we prove the exact independent upper bound up to unit load and the affine-space minimum at unit load. For simple tabulation with a fixed number of characters, the expected number of occupied buckets differs from fully random hashing by $O(1)$ uniformly over all loads. We determine the sharp worst-case relative error in minwise hashing, of order $1/n$ for two characters and $1/\sqrt n$ for three or more.

Finally we optimize over all masks of a finite pool of $M$ candidates. For the game in which a random mask must meet every nonempty witness set in a count not divisible by three, the value is $\theta_3+c_3/M+O(M^{-2})$ with an explicit positive algebraic constant $c_3=0.02723\ldots$.
\end{abstract}

\section{Isolation and occupancy}

A verifier has $n$ witnesses. Choose a uniform binary $d\times r$ matrix $H$ and keep the witnesses $x\in A\subseteq\F_2^r$ satisfying $Hx=b$, for an independent uniform $d$-bit string $b$. How often does at least one witness survive? How often does exactly one survive? Does matching either probability under fully independent hashing force all the other frequencies to match as well?

Write $N=2^d$ for the bucket count, $p=1/N$ and $\lambda=np$. Throughout, $d\ge1$ and $n=|A|\ge1$. Define
\[
 K=|A\cap H^{-1}(b)|,\qquad q_H(i)=N^{-1}|\{b:|A\cap H^{-1}(b)|=i\}|.
\]
Thus $\Pr[K=i]=\E_H q_H(i)$. The isolation probability for a uniform point of $A$ is $\sigma(A)=\E q_H(1)/\lambda$. Write $\rho(A)=\Pr_{a,b,c\gets A}[a+b+c\in A]$ for normalized additive energy. Draws are independent unless otherwise specified.

\subsection{Empty buckets and singletons}

\begin{theorem}[Binomial comparison at every load]\label{th:pgf}
For every $0\le z<1$, with $0^0=1$,
\[
                  \E z^K\ \ge\ (1-p+pz)^n .
\]
Equality for any such $z$ holds exactly when $A$ is affinely independent. In particular $\E|H(A)|\le N[1-(1-p)^n]$.
\end{theorem}

The bound is attainable whenever $r\ge n-1$. The proof uses a row of $H$ at a time. Section~\ref{sec:pgf} also quantifies the strict gap, including on sets with no four-point relations.

Write $\pi_\lambda=\Pois(\lambda)$, let $\TV$ be half the $\ell_1$ distance, and put
\[
 F_H(z)=\sum_i q_H(i)z^i,\qquad
 \delta_z=\E F_H(z)-(1-p+pz)^n.
\]
For positive constants $\ell\le\Lambda$, the notation $\asymp_{\ell,\Lambda}$ allows constants depending only on this interval.

\begin{theorem}[The empty fraction certifies the histogram]\label{th:empty}
Uniformly for $\ell\le\lambda\le\Lambda$ and $n\ge2$,
\begin{equation}\label{eq:mainhist}
 \delta_0+\frac1n\ \asymp_{\ell,\Lambda}\ \rho(A)\
 \asymp_{\ell,\Lambda}\ \Var_H q_H(0)\
 \asymp_{\ell,\Lambda}\ \E_H\TV(q_H,\pi_\lambda)^2 .
\end{equation}
In fact, uniformly for $0\le z<1$, one may replace $\delta_0$ by $\delta_z/(1-z)^4$ and $\Var_H q_H(0)$ by $\Var_H F_H(z)/(1-z)^4$.
\end{theorem}

Consequently if $N\to\infty$ and $n/N\to\lambda_0\in(0,\infty)$, we have the equivalences
\[
 \E q_H(0)\to e^{-\lambda_0},\qquad
 \rho(A)\to0,\qquad
 \TV(q_H,\pi_{\lambda_0})\xrightarrow{\Pr}0 .
\]
The last statement concerns the histogram of one shared matrix. The term $1/n$ is necessary even for affinely independent sets. Their binomial gap is zero, while their energy is $(3n-2)/n^2$.

\begin{theorem}[A singleton counterexample at every load above four]\label{th:overload}
Fix any real $\lambda_0>4$ and put $n=\lfloor\lambda_0 N\rfloor$. There are constants $C$ and $\epsilon>0$, depending only on $\lambda_0$, such that for every sufficiently large $d$ some $n$-point set in $\F_2^{d+C}$ satisfies
\[
  \left|\E q_H(1)-\lambda e^{-\lambda}\right|\le 2/N,\qquad
  \TV(q_H,\pi_\lambda)\ge\epsilon\quad\text{for every }H .
\]
The same construction can target the exact binomial singleton probability instead.
\end{theorem}

The gap for every matrix follows from bounded codimension. A surjective map has bounded fiber size, while a nonsurjective map leaves at least half the buckets empty. The main task is to find sets on both sides of the target within this dimension. Section~\ref{sec:over} does so without assuming the load is dyadic.

\subsection{The exact isolation problem}

\begin{theorem}[Independent hashing is extremal]\label{th:first}
For any set $A$ of $n$ distinct points in $\F_2^r$, $1\le n\le N=2^d$, $d\ge1$, and a uniform $d\times r$ matrix $H$,
\[
 \Pr_{H,\,x\gets A}\big[A\cap(x+\ker H)=\{x\}\big]\le(1-1/N)^{n-1}.
\]
Equality holds if and only if $A$ is affinely independent.
\end{theorem}

An affinely independent set attains the bound since translating one point to zero makes the other $n-1$ vectors linearly independent. A dependence can improve isolation at an individual point. Theorem~\ref{th:sharp} controls the average loss. In particular for $\ell\le n/N\le1$,
\begin{equation}\label{eq:singall}
 \lambda(1-p)^{n-1}-\E q_H(1)+1/n\ \asymp_{\ell}\ \rho(A).
\end{equation}
Thus either frequency certifies the Poisson law throughout this range. This includes $n/N\to1$ from above, since removing $o(N)$ points changes the histogram in total variation by $o(1)$ for every matrix. Section~\ref{sec:singstab} extends the singleton certificate to every fixed load up to $31/10$ (Theorem~\ref{ss-th:main} and Corollary~\ref{ss-cor:equiv}), and to load four for unions of independent or transverse flats, where the deficit is of order $\rho(A)^{3/2}$ and no better.

For the next two theorems specialize to $n=N$, so the expected fraction of singleton buckets equals $\sigma(A)$. Write
\[
      \kappa_d=\prod_{i=1}^d(1-2^{-i}),\qquad
      \kappa=\lim_{d\to\infty}\kappa_d=0.288788\ldots .
\]

\begin{theorem}[Extremes of linear isolation]\label{th:extreme}
For every $A$,
\begin{equation}\label{eq:main}
  \kappa_d\left(1+\frac{1-\rho(A)}8\right)
       \ \le\ \sigma(A)\ \le\ \frac1{\mathrm e}-c_*\rho(A)+O(N^{-1}),
\end{equation}
where $c_*=\mathrm e^{-1}(1-\mathrm e^{-1/6})-\cosh(1)+3/2>0.013$. The minimum is exactly $\kappa_d$, attained only on affine $d$-spaces. As $d\to\infty$ with the ambient dimension free to vary, the attainable limits form the closed interval $[\kappa,1/\mathrm e]$. Moreover
\begin{enumerate}
 \item $\sigma(A)\to\kappa$ exactly when $|A\mathbin{\triangle} L|=o(N)$ for some affine $d$-space $L=L_d$.
 \item $\sigma(A)\to1/\mathrm e$ exactly when $\rho(A)\to0$.
\end{enumerate}
\end{theorem}

The dimension-free upper bound in Theorem~\ref{th:first} at $n=N$ is slightly larger than $1/\mathrm e$ at finite $N$. For instance, four affinely independent points have isolation rate $27/64$. The energy estimates in \eqref{eq:finiteupper} give the stability statements at the upper endpoint.

Set $\pi=\Pois(1)$. For $x\in A$ write $Z_x=|\{y\in A\setminus\{x\}: Hy=Hx\}|$ and let $X$ be a uniform point of $A$, independent of $H$. Define
\[
 \rho_x=\Pr_{a,b\gets A}[a+b+x\in A],\qquad
 b_N=(1-1/N)^{N-1}.
\]
Thus $\E_x\rho_x=\rho(A)$. Here $\asymp$ allows positive absolute factors.

\begin{theorem}[A single frequency determines the Poisson law]\label{th:hashpois}
At unit load, for every $A$ and every $x\in A$,
\begin{align*}
 \TV(\Law(Z_x),\pi)&\asymp \rho(A)+\rho_x,\\
 \TV(\Law(Z_X),\pi)&\asymp \rho(A),\\
 \E_H\!\left[\TV(q_H,\pi)^2\right]&\asymp \rho(A)
 \asymp b_N-\sigma(A)+N^{-1}.
\end{align*}
In particular, as $d\to\infty$, each of the following is equivalent to $\sigma(A)\to1/\mathrm e$.
\begin{enumerate}
 \item $\sup_{x\in A}\TV(\Law(Z_x),\pi)\to0$.
 \item $\TV(\Law(Z_X),\pi)\to0$.
 \item For a single random $H$, $\TV(q_H,\pi)\to0$ in probability.
\end{enumerate}
\end{theorem}

\topic{Uniformity.}
The bounds are independent of the ambient dimension. In fact $\rho_x\le\sqrt{\rho(A)}$ by Cauchy--Schwarz applied to the law of $a+b$ and the translate $A+x$. Thus if $\rho(A)\le\delta$, the worst planted distance and the root mean square of the empirical distance are both $O(\sqrt\delta)$. The latter estimate concerns one matrix shared by all buckets. It implies
$\Pr_H[\TV(q_H,\pi)>\varepsilon]\le C\rho(A)/\varepsilon^2$.

\subsection{An application to simple tabulation}

For a key $x=(x_1,\ldots,x_c)$, simple tabulation returns $h(x)=\bigoplus_{i=1}^c h_i(x_i)$ using independent random tables. In the binary vector encoding with a separate unit vector for each position and character, this is precisely a random linear map. For minwise hashing use infinite independent bit strings and compare them lexicographically. For the $N$-bucket experiment take the first $d$ bits. We allow the alphabet to grow and keep $c$ fixed.

\begin{theorem}[Occupied buckets and minwise bias]\label{th:tab}
For simple tabulation on any $n$ distinct keys $X$,
\[
 0\le N[1-(1-1/N)^n]-\E|h(X)|\le O_c(1)
\]
uniformly over all $n,N$. For each fixed positive limiting load and $c\ge2$ the worst-case deficit is $\Theta_{c,\lambda}(1)$. For a query $q\notin X$,
\[
 \sup_{X,q}\left|(n+1)\Pr[h(q)<\min h(X)]-1\right|=
 \begin{cases}
  0 & c=1,\\
  \Theta(1/n)&c=2,\\
  \Theta_c(n^{-1/2})&c\ge3 .
 \end{cases}
\]
\end{theorem}

The change at three characters comes from triples whose bitwise sum in the vector encoding is the query. Two characters permit only $O(n)$ such triples. Three permit $\Theta(n^{3/2})$. These triples give the correction to the query-bucket probability up to $O_c(1/n)$ at fixed load. Section~\ref{sec:tab} proves these bounds. Appendix~\ref{sec:multi} shows that prescribing even two keys to precede $X$ can already give nonvanishing relative error. For every fixed number of prescribed keys, their minimum possible rank determines the worst-case ratio up to constant factors.

\subsection{Complementary projections of a permutation}

All vector spaces are binary. Set $V=\F_2^m$, $M=2^m$, $w=m-d$, $D=2^d$ and $W=2^w$, so $DW=M$. Logarithms are binary unless written $\ln$. For a permutation $f$ of $V$, its affine agreement is
\[
    \agr(f)=\max_{A,b}\Pr_{x\gets V}[f(x)=Ax+b],
\]
where $A$ need not be invertible. Choose independently a uniform $w$-dimensional linear space $U\le V$ and a uniform $d$-dimensional linear space $K\le V$. At a fixed $x$ define
\begin{equation}\label{eq:point}
 N_x=|\{x'\ne x:x'+x\in U,\ f(x')+f(x)\in K\}|.
\end{equation}
This is the number of competitors when one sees the cosets of $x$ modulo $U$ and of $f(x)$ modulo $K$. There are exactly $M$ cells for $M$ points. The permutation is fixed.

Put $\sigma_f=\Pr_{x\gets V,U,K}[N_x=0]$. The normalized energy of the graph is
\[
  \alpha=\Pr_{x,u,v\gets V}[f(x)+f(x+u)+f(x+v)+f(x+u+v)=0].
\]
\begin{theorem}[Permutation graphs]\label{th:pois}
For any permutations $f_m$ and $\min(d,w)\to\infty$,
\[
  \kappa+\frac{\kappa}{8}(1-\alpha)-o(1)
     \ \le\ \sigma_f\ \le\ \mathrm e^{-1}-c_*\alpha+o(1).
\]
The possible limits are exactly $[\kappa,1/\mathrm e]$. The lower endpoint occurs precisely when $\agr(f_m)\to1$. The following are equivalent.
\begin{enumerate}
 \item $\agr(f_m)\to0$.
 \item $\sigma_f\to1/\mathrm e$.
 \item $\sup_x\TV(\Law(N_x),\Pois(1))\to0$.
 \item For independent uniform $x$, $\Law(N_x)$ tends to $\Pois(1)$.
 \item For a single random pair $(U,K)$, the empirical distribution of the occupancies of all $M$ cells, including empty cells, tends in total variation to $\Pois(1)$ in probability.
\end{enumerate}
It suffices to attain the upper endpoint on one such sequence of dimensions. All five conclusions then hold for every such sequence.
\end{theorem}

We use the following nonuniform notion of one-wayness. The permutations are efficiently computable, and every polynomial-size circuit family inverts a uniform image with negligible probability.

\begin{corollary}[One-way permutations]\label{cor:owp}
For every such one-way permutation family and every sequence with $\min(d,w)\to\infty$, the isolation probability tends to $1/\mathrm e$. The competitor law tends to $\Pois(1)$ uniformly in the planted input. The empirical occupancy distribution for one random pair of projections converges to $\Pois(1)$ in total variation in probability.
\end{corollary}
\begin{proof}
If $Ax+b$ agrees with a permutation on a fraction $\beta$ of inputs and $|\ker A|=s$, then $\beta\le1/s$ by injectivity. On input $y$, sample a uniform solution of $Ax+b=y$ when one exists. This succeeds with probability at least $\beta/s\ge\beta^2$. Hardwire the affine map and fix the coins. Hence $\agr(f_m)$ is negligible and Theorem~\ref{th:pois} applies.
\end{proof}

\subsection{Finite pools}

Section~\ref{sec:finitepool} reverses the point of view. Instead of fixing linear hashing as the mask family, it fixes a pool of $M$ candidates and optimizes over all randomized masks. In the game where a mask must meet every nonempty witness set in a count not divisible by three, Theorem~\ref{fp-th:main} gives the value $v_{3,M}=\theta_3+c_3/M+O(M^{-2})$ with an explicit algebraic constant $c_3=0.02723\ldots>0$. The limit $\theta_3$ and its primal--dual certificate are due to \cite{count}. Corollary~\ref{fp-cor:inverse} gives the pool size needed for a prescribed excess over $\theta_3$.

\subsection{Technical overview}

\topic{Revealing rows.}
Replace independent thinning by true affine tests one row at a time. At each step every even zero sum among the survivors contributes a positive term to the generating function gap. Four-point relations alone give a lower bound in terms of energy. With one nonconstant Fourier character inserted, pairs take the place of four-point relations. This explains why even the variance of the empty fraction sees the energy.

\topic{A point can benefit from a dependence.}
Take $A=\{0,e_1,e_2,e_1+e_2,e_3\}$, with $e_i$ distinct basis vectors, and set $p=1/N$. With four possible competitors the independent isolation rate is $(1-p)^4$. At $e_3$ the four differences to the other points have just one relation, their sum being zero. The fourfold collision has probability $p^3$ instead of $p^4$. It enters inclusion--exclusion with a plus sign. At each of the other four points there is a relation among three differences. Direct calculation gives
\[
 \Pr_H[Z_x=0]-(1-p)^4=
 \begin{cases}
    p^3(1-p) & x=e_3,\\
   -p^2(1-p)^2 & x\ne e_3 .
 \end{cases}
\]
The average over the choice of witness is essential to Theorem~\ref{th:first}.

\topic{How to compare the opposing signs.}
At a fixed point $x$, isolation means that the kernel avoids all nonzero differences in $A+x$. A list of collision constraints of rank $h$ has probability $p^h$, regardless of its length. The broken-circuit identity of Whitney and Rota \cite{Whitney,Rota} cancels redundant constraints in pairs. The remaining sets are independent, so each set of size $j$ has weight $(-p)^j$. Starting from the full family of subsets gives the independent benchmark. Forbidding a broken circuit $B$ removes a term of sign $(-1)^{|B|}$, multiplied by a nonnegative factor measuring which extensions of $B$ remain. We can therefore bound losses and gains separately.

\topic{Two orders for two scales.}
A parallelogram through $x$ gives a forbidden pair of differences. Processing these pairs first turns the remaining family into the independent sets of a graph. A vertex-deletion identity gives a lower bound on the loss per pair. Summing over $x$ and controlling longer relations by the fourth Fourier moment yields the energy estimate in Section~\ref{sec:max}.

A set can have no parallelogram and still contain a long minimal affine dependence $C$. At each of its $s$ points the broken set has size $s-2$, whereas at an exterior point its size, when it occurs, is $s-1$. The extra factor $p$ limits the aggregate gain over exterior points. To obtain a matching loss, the interior broken set must still be present when we process it. Smaller forbidden sets could have eliminated it already. Section~\ref{sec:sharp} therefore processes the largest affine circuits first. An interior broken set then survives until its own turn. Only circuits differing in a few points can block its short extensions. Counting those overlaps yields the finite deficit in Theorem~\ref{th:sharp}.

\topic{From the mean to a random histogram.}
A greedy basis expansion controls two uniform buckets under the same matrix. The coefficients give a weighted estimate on the fluctuations of the histogram. This is where the common matrix matters. The row comparison alone concerns only its average. Above load four, a small flat increases the empty probability enough that additional independent points create a net gain in singletons. We realize this calculation in bounded codimension, where no matrix can have a Poisson histogram.

\topic{From a bucket to the minimum.}
Condition on the query hash. A minimum is an avoidance event in a target of variable measure. In the row argument we can now have odd relations. Thinning the survivors a second time gives a rank factor that suppresses the error at large loads. This makes the bound integrable and isolates the effect of three-key relations.

\topic{The other endpoint and the permutation application.}
Growing a random kernel one direction at a time gives the affine-space minimum. A missing sum in a translate permits a collision in a quotient before the final direction is chosen, strictly increasing the chance of survival. For permutations we condition on an output coset and apply the set results to its preimage. The approximate homomorphism theorem of Gowers, Green, Manners and Tao \cite[Corollary~1.5]{GGMT} connects the resulting energy estimate to agreement with affine maps.

\subsection{Related work}

Alon, Dietzfelbinger, Miltersen, Petrank and Tardos \cite{ADMPT} studied large buckets under linear hashing. At unit load Jaber, Kumar and Zuckerman \cite{LHO} proved the optimal worst-case order $O(\log N/\log\log N)$ for the expected maximum load over binary linear maps. Kumar \cite[Theorems~1 and~2]{Kumar} bounds the expected average loads of the heaviest and lightest $k$ buckets using Poisson tail thresholds for every $k$. At unit load his upper bound for the expected maximum is the fully random expectation plus $3/2+o(1)$.

For $0<z<1$ and $r\ge d$, Kumar's log-potential estimate \cite[Theorem~7]{Kumar}, in our notation, gives $\E\ln F_H(z)\le\lambda(z-1)$. Theorem~\ref{th:pgf} gives $\ln\E F_H(z)\ge n\ln(1-p+pz)$. Jensen's inequality puts the mean logarithm below the logarithm of the mean, so the former estimate alone does not give the latter. Comparing sums of ordered loads also does not directly compare singletons. A balancing move can create two singletons by changing $(2,0)$ to $(1,1)$, or destroy one by changing $(3,1)$ to $(2,2)$.

For two-character tabulation the keys are edges of a bipartite graph. Avoidance of zero means that random vertex colors form a proper coloring. The sign of the empty-bucket comparison in this case follows from Csikv\'ari and Lin \cite[Corollary~1.2]{CL}, even for arbitrary integer color counts. Keeping each edge independently with probability $1-z$ gives the corresponding generating function comparison. Theorem~\ref{th:pgf} treats arbitrary binary point configurations.

Aamand and Thorup \cite[Theorem~1.1]{AT} bound the absolute error in expected occupied count by $n^{2-1/c}/N$ in our notation. At fixed load this is $O(n^{1-1/c})$. Their distinguished-query probability error is at most $2n^{2-1/c}/N^2$. We give a uniform constant bound on the count error and sharp fixed-load orders for the query itself. P\v{a}tra\c{s}cu and Thorup \cite[Section~3]{PT} prove relative minwise error $O((\log n)^2/n^{1/c})$ for simple tabulation. Theorem~\ref{th:tab} determines the worst-case order for the same hashing scheme. The proof uses the even-tuple and moment methods of \cite{DKRT}.

Random linear inclusions provide another perspective. Mikhailov \cite{Mik} studies intersections of prescribed sets with random kernels. Kopyttsev and Mikhailov \cite{KM,KMerr} study Poisson limits and approximation for random inclusions. For a fixed $x$ our competitor count is the number of solutions of $Hv=0$ in $(A+x)\setminus\{0\}$. Theorem~\ref{th:hashpois} gives two-sided estimates in terms of additive energy for both the planted law and the empirical distribution of one hash. The latter requires controlling two solution counts with the same matrix.

\topic{Companion paper.}
The companion paper \cite{owt} implements the experiment \eqref{eq:point} inside one fixed systematic linear map with $O(m^2)$ blocks, and uses Theorem~\ref{th:pois} to determine the ordered width at which every one-way permutation attains the upper endpoint. That result appeared in an earlier working version of the present paper.

\section{Why affine spaces minimize isolation}\label{sec:min}

In this section and Section~\ref{sec:max}, $|A|=N=2^d$. We first prove the lower bound and rigidity in Theorem~\ref{th:extreme}.

\subsection{Avoiding a set by a random subspace}

Fix $x\in A$ and set $B=A+x$, so $0\in B$. Embed the ambient space into $\F_2^R$ by padding with zeros, and write $Q=2^R$. The unrestricted random map on the larger space restricts to the original law. It has rank $d$ except with probability at most $(N-1)/Q$, by testing each nonzero linear combination of its rows. Conditional on full rank its kernel is a uniform $(R-d)$-space. We will let $R\to\infty$ with $A$ fixed.

Grow that kernel one basis vector at a time. Write $U_i$ for the span after $i$ steps. Given $U_i\cap B=\{0\}$, the next vector is uniform outside $U_i$ and must avoid $U_i+B$. If $\pi_i$ is the quotient by $U_i$, the exact conditional survival probability is
\begin{equation}\label{eq:survive}
 \frac{Q-2^i|\pi_i B|}{Q-2^i}
     =\frac{Q-2^i N}{Q-2^i}+
       \frac{2^i}{Q-2^i}(N-|\pi_i B|).
\end{equation}
The product of the first terms over $0\le i<R-d$ is
\[
             \prod_{i=0}^{R-d-1}\frac{1-2^{i+d-R}}{1-2^{i-R}}
                  =\frac{\kappa_{R-d}\kappa_d}{\kappa_R}
                  \longrightarrow\kappa_d .
\]
Here $\kappa_0=1$. This baseline is exact for a subspace $B$, since then every surviving quotient is injective on $B$. Equivalently, a random linear map on a $d$-space is injective with probability $\kappa_d$.

\subsection{A strict gain for missing sums}

Keep the second term of \eqref{eq:survive} at the last step only. Put $U'=U_{R-d-1}$ and $T=|U'|=Q/(2N)$. Count unordered pairs $\{a,b\}\subset B$ with $\delta=a+b\notin B$, and denote their number by $s(B)$. A given such pair has $\delta\in U'$ with probability $(T-1)/(Q-1)$. Given this event, $U'/\langle\delta\rangle$ is a uniform $(R-d-2)$-space in the $(R-1)$-dimensional quotient.

In this quotient require avoidance of all nonzero images of $B\cup(a+B)$. The points $a$ and $b$ have the same image because $a+b=\delta$. Also $0\in B\cap(a+B)$ since $a\in B$. Thus restoring zero to the nonzero images leaves at most $2N$ elements. The baseline calculation in the quotient, with $d+1$ in place of $d$, gives conditional success probability at least $\kappa_{d+1}$ for $R\ge d+2$. Success implies $U'\cap B=\{0\}$ and the coset $a+U'$ contains exactly $a,b$ from $B$. Indeed, if $c\in B\cap(a+U')$ then $a+c\in U'\cap(a+B)$, so its image vanishes and $a+c\in\{0,\delta\}$. Distinct successful pairs therefore charge distinct cosets, each adding one to $N-|\pi_{R-d-1}B|$.

The unconditional gain at the final step is at least
\[
       \frac{T}{Q-T}\,s(B)\,\frac{T-1}{Q-1}\,\kappa_{d+1}.
\]
Averaging over $x$ gives $\E_x s(A+x)=N^2(1-\rho(A))/2$ by the definition of energy. Letting $R$ tend to infinity gives the finite estimate
\begin{equation}\label{eq:lowerfinite}
 \sigma(A)\ \ge\ \kappa_d+
          \frac{N\kappa_{d+1}}{4(2N-1)}(1-\rho(A))
       =\kappa_d\left(1+\frac{1-\rho(A)}8\right).
\end{equation}
If $\rho(A)=1$ then $A+x$ is closed under addition and contains zero. This proves the exact minimum and equality case.

\subsection{Rigidity near the minimum}

Suppose $\rho(A)=1-\varepsilon$ with $\varepsilon<1/32$. Choose $x$ such that for $B=A+x$ the function $r(v)=|B\cap(B+v)|/N$ satisfies $\E_{b\gets B}r(b)\ge1-\varepsilon$. The quantity $1-r(v)$ is subadditive by the triangle inequality for symmetric differences. Put
\[
               S=\{b\in B:r(b)\ge7/8\},\qquad L=S+S .
\]
We have $0\in S$ and $|S|\ge(1-8\varepsilon)N$. Every $v\in L+L$ has $r(v)\ge1/2>16\varepsilon$. At most $16\varepsilon N$ ordered representations $v=b+b'$ with $b,b'\in B$ use a point outside $S$. Thus $v\in L$, proving that $L$ is a subspace. Every element of $L$ has $r(v)\ge3/4$, and $\sum_v r(v)=N$, so $N/2<|L|\le4N/3$. Since $N$ is a power of two, $|L|=N$ and
\begin{equation}\label{eq:rigid}
                       |A\mathbin{\triangle}(x+L)|\le16\varepsilon N .
\end{equation}
Conversely modifying $o(N)$ points changes the singleton count in at most $o(N)$ buckets for every hash. Together with \eqref{eq:lowerfinite} this proves the lower-end stability statement.

\section{Why the Poisson rate is maximal}\label{sec:max}

Write $p=1/N$, $b_N=(1-p)^{N-1}$ and $\gamma_N=(3N-2)/N^2$. We prove the explicit bounds
\begin{equation}\label{eq:finiteupper}
 b_N-(\mathrm e-5/2)\rho
 \ \le\ \sigma(A)\ \le\
 b_N\big[1-(1-\mathrm e^{-1/6})(\rho-\gamma_N)\big]
       +(\cosh(1)-3/2)\rho ,
\end{equation}
where $\rho=\rho(A)$. The gap between the two coefficients on the right gives $c_*>0$. Thus the energy controls how much isolation falls short of the limiting independent rate.

\subsection{Removing broken circuits}

Fix $x\in A$ and write $S=(A+x)\setminus\{0\}$. For a family $\mathcal D$ of subsets of $S$ put $Z(\mathcal D)=\sum_{I\in\mathcal D}(-p)^{|I|}$. If $\mathcal D$ is closed under subsets then
\begin{equation}\label{eq:down}
                           0\le Z(\mathcal D)\le1 .
\end{equation}
Indeed for the level sizes $a_i$, double counting gives $(i+1)a_{i+1}\le(|S|-i)a_i$. The alternating terms decrease in magnitude since $p|S|<1$. Forbidding all supersets of $B$ in such a family removes weight $(-p)^{|B|} Z(\mathcal D_B)$, where $\mathcal D_B=\{I\subseteq S\setminus B:I\cup B\in\mathcal D\}$ is again closed under subsets.

A circuit is a minimally dependent set. Order $S$ and call a circuit with its least element removed a broken circuit. Let $\mathcal D$ consist of all subsets containing no broken circuit. Then
\begin{equation}\label{eq:broken}
         \Pr_H[\ker H\cap S=\varnothing]
          =\sum_{I\subseteq S}(-1)^{|I|}p^{\rk I}=Z(\mathcal D).
\end{equation}
The first equality is inclusion--exclusion. The second is the matroid form of Whitney's broken-circuit theorem \cite{Whitney,Rota}. For completeness, whenever some $e\in S$ is spanned by elements of $I$ greater than $e$, toggle the greatest such $e$ in $I$. This is a rank-preserving, sign-reversing involution. A minimal representation of $e$ exhibits a broken circuit in $I$, and conversely every broken circuit permits a toggle. The surviving sets are independent.

Let $c_j(x)$ count the $j$-element circuits in $S$, and put $t=c_3(x)$. First forbid the $t$ broken pairs. They are distinct because a pair determines its missing third point by addition. At each stage the surviving family consists of the independent sets of a graph $G$. Write $Z_G$ for its weight. Deleting a vertex never decreases $Z_G$, by
\[
      Z_G=Z_{G-v}-pZ_{G-N_G[v]}
\]
and \eqref{eq:down}, where $N_G[v]$ is the closed neighborhood. Forbidding a new pair $u,v$ removes $p^2$ times the weight of the graph induced outside $N_G[u]\cup N_G[v]$. Hence it removes at least $p^2 Z_G$. Starting with $b_N$, the weight after these pairs is at most $b_N\exp(-tp^2)$.

A circuit of size $j$ has a broken set of size $j-1$. Forbidding it increases the weight only when $j$ is even, and the increase is then at most $p^{j-1}$. The signed bound therefore sums only over $j=2k$ with $k\ge2$. The absolute bound counts both parities.
\begin{align}
  Z(\mathcal D)&\le b_N\exp(-tp^2)+
              \sum_{k\ge2} c_{2k}(x)p^{2k-1}, \label{eq:signed}\\
  |Z(\mathcal D)-b_N|&\le\sum_{j\ge3}c_j(x)p^{j-1}. \label{eq:abs}
\end{align}

\subsection{Counting circuits by energy}

For a uniform $x\in A$,
\begin{equation}\label{eq:circuit}
      \E_x[t p^2]=\frac{\rho-\gamma_N}{6},\qquad
      c_j(x)p^{j-1}\le\frac{\rho}{j!}\quad(j\ge4).
\end{equation}
For the first identity count ordered pairs in $A+x$ whose sum also belongs to $A+x$. The $3N-2$ choices with a zero entry or equal entries are degenerate. Each triangle contributes six of the remaining pairs.

For the second bound, take $j-1$ independent uniform points of $B=A+x$. Each circuit contributes $j!$ ordered lists whose sum belongs to $B$. If $\nu$ is the uniform probability measure on $B$, with $\widehat\nu(\xi)=\E_{b\gets B}(-1)^{\xi^\top b}$, the probability of such membership is
\[
 \frac{N}{2^r}\sum_{\xi}\widehat\nu(\xi)^j
       \le \frac{N}{2^r}\sum_{\xi}|\widehat\nu(\xi)|^4=\rho .
\]
Indeed it is $N$ times the probability that $j$ independent points sum to zero. The fourth power gives exactly the translation-invariant energy.

Finally $tp^2\le1/6$ since a pair belongs to at most one triangle. On $[0,1/6]$ the exponential $\exp(-z)$ lies below the chord $1-6(1-\mathrm e^{-1/6})z$. Apply this to \eqref{eq:signed}, average and use \eqref{eq:circuit}. The sum of $1/j!$ over even $j\ge4$ is $\cosh(1)-3/2$. The absolute bound uses $\sum_{j\ge3}1/j!=\mathrm e-5/2$. This proves \eqref{eq:finiteupper} and the upper endpoint characterization.

To realize all limits, use ambient dimension $N$. A set of $N$ basis vectors has energy $\gamma_N$ and reaches the upper endpoint asymptotically. An affine $d$-space realizes the minimum. Move from one set to the other by replacing one point at a time. Each replacement changes at most two bucket indicators, so the expected rates change by at most $2/N$ per step. Every intermediate limit is attained. This finishes Theorem~\ref{th:extreme}.

\section{The exact maximum at every load up to one}\label{sec:sharp}

Let $A$ now have any size $1\le n\le N=2^d$, still with $N$ buckets. We keep $\sigma$ as the probability of isolation for a uniform point. Let $a_s$ count the affine circuits of size $s$ in $A$, namely the minimal nonempty even sets with sum zero. Write
\[
 p=1/N,\qquad b_{n,N}=(1-p)^{n-1},\qquad
 W_s=a_s p^{s-1},\qquad D=\sum_{s\ge4}sW_s .
\]
All sums over affine circuit sizes use only even indices.

\begin{theorem}[Finite deficit]\label{th:sharp}
For every such set,
\[
 \frac{D}{200}\ \le\ \frac nN\big(b_{n,N}-\sigma(A)\big)\ \le\ D .
\]
Thus the independent rate is an upper bound, with equality precisely for affinely independent sets. In particular it is the maximum when the ambient dimension is at least $n-1$.
\end{theorem}

The factor $n/N$ converts point isolation to the probability of a singleton in a uniform bucket. The estimate detects even one long dependence in a set without parallelograms. We use two orders of removing broken circuits to analyze the same probability.

\subsection{Accounting for each affine circuit}

At anchor $x$ identify $A\setminus\{x\}$ with its translate by $x$. Use \eqref{eq:broken}. All link weights lie in $[0,1]$ by \eqref{eq:down}, since $n\le N$. The initial weight is $b_{n,N}$. The following cases exhaust the translated circuits.

\begin{itemize}
\item An affine circuit $C$ of size $s$ gives an odd translated circuit $C\setminus\{x\}$ at each $x\in C$. Its broken set $B=C\setminus\{x,e\}$, where $e$ is least in $C\setminus\{x\}$, incurs a loss $p^{s-2}Z(\mathcal D_B)$ when forbidden.
\item At $x\notin C$, the set $C$ itself may be an even translated circuit. Its broken set incurs a gain of at most $p^{s-1}$.
\end{itemize}
Indeed, an odd translated dependence becomes an affine dependence by adjoining $x$, and an even one already is affine. Minimality in the odd case works in both directions by the same correspondence for proper subsets.

Multiply the sum over anchors by $1/N$. The total loss from size $s$ is at most $sW_s$, proving the upper estimate on the deficit. The gain from that size is at most $(n-s)W_s/N$. Thus if the average interior link weight at this size is at least $z_s$, its net contribution to the deficit is at least
\begin{equation}\label{eq:charge}
 s W_s \big(z_s+1/N-1/s\big).
\end{equation}
We may average over auxiliary choices of orders. The final probability is unchanged.

\subsection{Many parallelograms}

First suppose $24a_4\ge 2N^2/5$. Process the broken pairs first. The graph estimate of Section~\ref{sec:max} applies with initial weight $b_{n,N}\ge \mathrm e^{-1}$. If there are $t$ pairs at one anchor then $tp^2\le1/6$ and the loss is at least $6b_{n,N}(1-\mathrm e^{-1/6})tp^2$. Since $\sum_x t=4a_4$, the total normalized loss exceeds $1.355W_4$.

Write $E_4=3n^2-2n+24a_4$ for the number of ordered zero-sum quadruples. For every even $s\ge 4$ the number of ordered zero sums of length $s$ is at most $n^{s-4}E_4$ by the Fourier calculation in \eqref{eq:circuit}. Consequently
\[
 W_s\le\frac{E_4}{N^3s!}\le\frac{204 W_4}{s!}.
\]
The gain summed over $s\ge6$ is less than $0.289 W_4$ and $D<6W_4$, by summing the even factorial series. Including the gain at size four leaves more than $0.066 W_4$. This proves the claim in this case.

\subsection{Few parallelograms}

Assume $24a_4<2N^2/5$. At each anchor use a uniform ordering of the points to define the breaks. Process the broken sets in \emph{decreasing affine circuit size} $s$. At equal $s$, process interior circuits before exterior ones, breaking ties within the interior group by a second uniform permutation, independent of the point order defining the breaks.

Fix $x\in C$ and the interior break $B=C\setminus\{x,e\}$. Its link is nonempty. Every earlier broken set has size at least $s-2$, and one of size $s-2$ equal to $B$ would have the same missing point $e=x+\sum_{b\in B}b$, hence be the same circuit. Let $m$ be the number of individually allowed vertices in the link, and $V$ the number of forbidden unordered pairs among these vertices. We have
\begin{equation}\label{eq:linkZ}
 Z(\mathcal D_B)\ \ge\
 1-mp+\frac23\left(\binom m2-V\right)p^2
 \ \ge\ \max\left\{\frac{s-1}{N},\ \frac13-\frac{2V}{3N^2}\right\}.
\end{equation}
For the first inequality truncate the alternating series through triples. The link level sizes satisfy $a'_2=\binom m2-V$ and $3a'_3\le m a'_2$. Since $mp<1$,
\[
 a'_2p^2-a'_3p^3\ \ge\ a'_2p^2(1-mp/3)\ \ge\ \tfrac23 a'_2p^2 .
\]
For the second inequality use $m\le n-s+1$ and the decrease of $1-mp+\frac23\binom m2p^2$ up to $N-1$, where it is at least $1/3$.

\begin{lemma}\label{lem:linkV}
Put $T=(2N+\sqrt{2N^3/5})/6$. At every such circuit and anchor,
\[
 \E V\ \le\ T+\binom{s-2}2
      \min\left\{\frac T2,\ \frac{3T}{s-3}+\frac N4\right\}.
\]
If $A$ contains no affine circuit of size four or six, then $V=0$.
\end{lemma}
\begin{proof}
For $v\ne0$ write $m_v=|A\cap(A+v)|$. Then
\[
 \sum_{v\ne0}(m_v-2)_+^2\le\sum_{v\ne0}m_v(m_v-2)=24a_4,
\]
since each nonzero multiplicity is even. To count triples of distinct points of prescribed sum $y$, fix the first point $u\ne y$ and count ordered pairs with sum $u+y$. Cauchy--Schwarz bounds the number of unordered triples by $(2n+\sqrt{24na_4})/6\le T$.

A forbidden pair $K$ of allowed vertices must be used in full by some earlier broken set contained in $B\cup K$. Earlier exterior breaks are too large. An earlier interior break of affine size $s+2$ must equal $B\cup K$, so its circuit is $\{x\}\cup B$ together with a triple of sum $e$. For any fixed order each such circuit gives at most one $K$. This costs at most $T$.

At affine size $s$, the earlier break equals $(B\setminus\{a,b\})\cup K$ for some pair $\{a,b\}\subseteq B$. Condition on the identity of $e$. Put $L=B\setminus\{a,b\}$. The other circuit is $\{x\}\cup L$ together with a triple $R$ disjoint from $\{x\}\cup L$ of sum $e+a+b$. For a fixed distinct candidate circuit its chance to precede $C$ in the independent tie order is $1/2$. This gives $T/2$ per removed pair.

For a second bound, at most $N/2$ triples contain $e$, since the other two points sum to $a+b\ne0$. Charge $N/4$ for these. Otherwise a point of $R$ must precede all of $L$ in the order defining the breaks. Give points independent uniform ranks in $[0,1]$. Conditional on $e$ being least in $C\setminus\{x\}$, a point in $\{a,b\}$ precedes all of $L$ with probability $1/(s-3)$. A point outside $C$ has probability
\[
 \frac1s+\left(1-\frac1s\right)\frac1{s-3}\le\frac2{s-3}.
\]
Indeed the rank of $e$ has mean $1/s$, and the remaining ranks in $C\setminus\{x,e\}$ are conditionally uniform above it. Take the minimum of an empty $L$ to be one. A union bound over the three points, followed by the independent factor $1/2$, gives $3T/(s-3)$. This calculation allows $R$ to meet $\{a,b\}$.

In both cases the symmetric difference of the two distinct affine circuits is a nonempty even zero sum of size at most six. It contains an affine circuit of size four or six.
\end{proof}

\subsection{Summing the losses}

For $s\le\sqrt N$ we claim $\E Z(\mathcal D_B)-1/s\ge 0.01$. Indeed put $u_s=(2/s^2+0.64/s)/6$, so $T/N^2\le u_s$. For $s=4,6,8,10$ the bound
\[
 \E V/N^2\le \big(1+(s-2)(s-3)/4\big)u_s
\]
gives respective upper bounds $0.072$, $0.109$, $0.159$ and $0.211$, which suffice by \eqref{eq:linkZ}. For $s\ge12$, Lemma~\ref{lem:linkV} gives
\[
 \E V/N^2\le (1+3s/2)u_s+1/8 < 0.34
\]
by substitution at $12$ and monotonicity. This proves the claim.

For $s>\sqrt N$ the coefficient in \eqref{eq:charge} after dividing by $sW_s$ is at least $s/N-1/s>0$. This already proves the exact maximum and its equality case. For the quantitative version, when $s=4,6,\ldots,18$ this coefficient is at least $1/96$. Indeed the largest powers of two strictly below $s^2$ are $8,32,32,64,128,128,128,256$, respectively.

If there is no four- or six-circuit, Lemma~\ref{lem:linkV} gives $Z\ge1/3$ throughout. Otherwise $D\ge 4/N^5$. The remaining tail, over $s\ge20$ with $s>\sqrt N$, satisfies
\[
 \sum_{\rm tail} sW_s\le \frac1{N^5}\sum_{s\ge20}\frac{s^{11}}{s!}
 < \frac{.0001}{N^5}.
\]
Here $a_s\le N^{s-1}/s!$ since the last point is forced, and the series even over all integers has consecutive ratio at most $(21/20)^{10}/20<0.082$. Thus the terms with coefficient at least $0.01$ account for more than half of $D$. This finishes Theorem~\ref{th:sharp}.

For \eqref{eq:singall}, the contribution of four-circuits to $D$ is $\lambda^3(\rho(A)-\gamma_n)/6$ with $\gamma_n=(3n-2)/n^2$. The Fourier count in Section~\ref{sec:max}, applied with $n$ points, gives $a_s\le n^{s-1}\rho(A)/s!$ for $s\ge4$. Hence $D\le\rho(A)\sum_{s\ge4}\lambda^{s-1}/(s-1)!$. Use $\gamma_n\asymp1/n$ and $\ell\le\lambda\le1$.

\topic{Example.}
Let $A$ consist of $s-1$ independent basis vectors and their sum for even $s\ge4$. The only circuit is the full set. For each anchor exactly one broken set of size $s-2$ is removed, with one remaining free vertex. Thus $\sigma(A)=b_{s,N}-p^{s-2}(1-p)$. For $s\ge6$ there are no nondegenerate additive quadruples. The strict finite gap can therefore be invisible to the fourth moment alone.

\section{Empty buckets at every load}\label{sec:pgf}

\subsection{A row at a time}

\begin{proof}[Proof of Theorem~\ref{th:pgf}]
Write $t=1-z$. Let $S_i$ be the survivors after the first $i$ affine tests, that is, the points satisfying the first $i$ equations in $Hx=b$. Put $a_i=2^{-i}$ and
\[
              P_i=\E(1-pt/a_i)^{|S_i|}.
\]
The base and final values are $(1-pt)^n$ and $\E z^K$. The intermediate quantity applies independent thinning for the rows still to come.

Fix $i<d$, condition on $S=S_i$ and put $u=pt/a_i\le1/2$. Write $\chi(x)=+1$ for rejection by the next test and $-1$ for survival. Then
\[
             (1-2u)^{|S_{i+1}|}=\prod_{x\in S}(1-u+u\chi(x)).
\]
The expectation of a product of signs vanishes unless the lifted vectors $(x,1)$ sum to zero. In that case the number of signs is even and their product is identically one. Thus
\begin{equation}\label{eq:row}
 P_{i+1}-P_i=\E\!\!\sum_{\substack{\varnothing\ne J\subseteq S_i\\\sum_{x\in J}(x,1)=0}}
                  u^{|J|}(1-u)^{|S_i|-|J|}\ \ge0 .
\end{equation}
Every affine dependence already makes the first increment positive. With none, all increments vanish. Sum over $i$ and take $z=0$ for the image bound.
\end{proof}

\topic{A quantitative bound from planes.}
Put $\gamma_n=(3n-2)/n^2$. There are $n^3(\rho-\gamma_n)/24$ four-point affine circuits, by the same count as in \eqref{eq:circuit}. Each reaches row $i+1$ with probability $a_i^3$. Its affine span consists of those four points, so every other point still survives with conditional probability $a_i$. By Jensen's inequality the conditional mean of the last factor in \eqref{eq:row} is at least
\[
 (1-u)^{a_i(n-4)}\ge 2^{-2\lambda t}
\]
using $1-u\ge 2^{-2u}$ on $[0,1/2]$. Since $\sum_{i<d}a_i^3(pt/a_i)^4=(1-p)p^3t^4$, we obtain
\begin{equation}\label{eq:plane}
 \boxed{\displaystyle
     \delta_z\ge\frac{(1-p)\lambda^3 t^4}{24}\,2^{-2\lambda t}
                  \big(\rho(A)-\gamma_n\big).}
\end{equation}
Keeping just the final row replaces $(1-p)/24$ by $1/48$.

\subsection{A finite bound including long circuits}

Let $\mathcal C$ consist of all affine circuits of $A$. Their lifts are the minimal nonempty sets of vectors summing to zero. Define
\[
 W(t)=\sum_{C\in\mathcal C}p^{|C|-1}t^{|C|},\qquad
 J(v)=\sum_{\substack{h\ge4\\ h\ {\rm even}}}\frac{h v^{h-2}}{(h-1)!}.
\]
Thus $W'(1)$ is the quantity $D$ of Section~\ref{sec:sharp}. The generating function inequality alone cannot be differentiated to compare singleton coefficients.

\begin{theorem}[All-circuit comparison]\label{th:allcircuits}
For every $0<t\le1$ at any load,
\[
   (1-p)2^{-2\lambda t-tJ(\lambda t)}W(t)
       \ \le\ \delta_{1-t}\ \le\ (1-p)e^{\lambda t}W(t).
\]
\end{theorem}
\begin{proof}
For the lower bound retain only circuits in \eqref{eq:row}. If $C$ has size $s$, write $f_C=|(A\cap\operatorname{aff} C)\setminus C|$. The event $C\subseteq S_i$ has probability $a_i^{s-1}$. On that event the $f_C$ additional points are forced, and the rest still survive individually with probability $a_i$. The argument of \eqref{eq:plane} now gives a conditional factor at least $2^{-2\lambda t-t f_C}$, since $u\le t/2$. The sum of $a_i^{s-1}u^s$ over rows is $(1-p)p^{s-1}t^s$.

We bound the weighted mean of $f_C$. Each extra point $x$ is the sum of either of two complementary odd subsets of $C$. These are its only two representations by lifted vectors of $C$, as $C$ has nullity one. Both parts have size at least three. Adjoining $x$ to each gives two circuits $D_1,D_2$ meeting only in $x$, of sizes $v\le h$ after ordering. To see minimality, a dependence through $x$ in a proper subset would give a third representation. The two circuits recover $C$ by symmetric difference. Charge the pair $(C,x)$ to $D_1$. For fixed $D_1$ there are at most $h$ choices of $x$ and at most $n^{h-2}/(h-1)!$ choices of $D_2$ through $x$, since the last point is forced. The ratio of the weights of $C$ and $D_1$ is $(pt)^{h-2}$. Hence
\[
          \sum_C p^{|C|-1}t^{|C|} f_C\le J(\lambda t)W(t).
\]
Jensen's inequality for $2^{-t f_C}$ gives the claim, with the empty family immediate.

For the upper bound, order the lifted points. Scan any subset from greatest to least, keeping an entry if it increases rank. For an independent set $I$ put
\[
 R(I)=\{e\notin I:e\text{ is spanned by the members of }I\text{ greater than }e\}.
\]
The subsets that yield $I$ are exactly $I\cup L$ with $L\subseteq R(I)$. The probability that all entries of a subset hit the target is $p$ to the rank of its lifted vectors. Expanding both generating functions and grouping by this scan gives
\begin{equation}\label{eq:scan}
 \delta_{1-t}=\sum_{I\ {\rm independent}}(-pt)^{|I|}
            \big[(1-t)^{|R(I)|}-(1-pt)^{|R(I)|}\big].
\end{equation}
The bracket has magnitude at most $(1-p)t|R(I)|$. Each $e\in R(I)$ determines a unique circuit $C\subseteq I\cup\{e\}$ whose least entry is $e$. For fixed $C$ the sets $I$ contain $C\setminus\{e\}$, so their absolute weights sum to at most $(pt)^{|C|-1}(1+pt)^n$. Sum over circuits.
\end{proof}

By the Fourier count of Section~\ref{sec:max}, $a_s\le n^{s-1}\rho/s!$ for $s\ge4$, as the sum of $s-1$ independent points lies in $A$ with probability at most $\rho$. Thus $W(t)\le C_\Lambda t^4\rho$ if $\lambda\le\Lambda$. Combining this with \eqref{eq:plane} and $1/n\le\gamma_n\le3/n$ proves the comparison of the mean gap and energy in Theorem~\ref{th:empty}.

\section{From one frequency to the full distribution}\label{sec:moments}

We finish Theorem~\ref{th:empty} and prove Theorem~\ref{th:hashpois}. Assume $\ell\le\lambda=np\le\Lambda$ and put $\rho=\rho(A)$ and $\pi=\pi_\lambda$. For the planted variables $Z_x,Z_X$, use the definitions in the introduction with $n$ points in $N$ buckets. We compare the loads of two independent uniform buckets under one shared hash. For the converse we exhibit Fourier coefficients of the empty frequency that already account for fluctuations on the scale of the energy.

\subsection{A weighted comparison for two buckets or a planted point}

For a signed measure $\xi$ on $\mathbb Z_{\ge0}^b$, identified with its generating series, put
\[
 \|\xi\|_{[k]}=\sum_{\mathbf a}(1+|\mathbf a|)^k|\xi(\mathbf a)|,
 \qquad |\mathbf a|=\sum_i a_i .
\]
This norm is submultiplicative for products of series, since $1+u+v\le(1+u)(1+v)$. At $k=0$ the norm of a difference of laws is twice total variation.

\begin{lemma}[Weighted Poisson approximation]\label{lem:weighted}
Let $K_1,K_2$ be the loads of two independent uniform bucket labels under the same $H$. For every fixed integer $k\ge0$,
\begin{align}
 \|\Law(Z_x)-\pi\|_{[k]}&\le C_{k,\Lambda}(\rho+\rho_x) &&(x\in A),\nonumber\\
 \|\Law(K_1,K_2)-\pi\otimes\pi\|_{[k]}&\le C_{k,\Lambda}\rho .\label{eq:weighted}
\end{align}
\end{lemma}
\begin{proof}
Use one list $(A+x)\setminus\{0\}$ for $Z_x$. For the two buckets, use two lists of $n$ vectors each,
\[
          (a,1,0)\quad\text{and}\quad(a,0,1)\qquad(a\in A),
\]
and apply the uniform matrix $[H\mid b_1\mid b_2]$. In either case count zero images separately for each list. Write $b$ for the number of lists and $E$ for the index set. Write $v_e$ for an indexed vector and set $z_e=z_{c(e)}$ with one variable per list $c(e)$. The joint generating polynomial for the uniform matrix is
\[
 P(\mathbf z)=\sum_{J\subseteq E}p^{\rk J}\prod_{e\in J}(z_e-1).
\]
The independent Bernoulli polynomial $P_0$ replaces $\rk J$ by $|J|$.

\topic{Grouping by a greedy basis.}
Fix an order on $E$. Scan $J$ from greatest to least, keeping an entry if it increases the rank of the entries already kept. For an independent set $I$, let $R(I)$ consist of the indices outside $I$ spanned by the earlier members of $I$. The scan keeps exactly $I$ on the sets $I\cup L$ with $L\subseteq R(I)$. Summing over $L$ gives
\[
 P(\mathbf z)=\sum_{I\ {\rm independent}}
      p^{|I|}\prod_{e\in I}(z_e-1)\prod_{e\in R(I)}z_e .
\]
This is the same cancellation as in \eqref{eq:broken}, now retaining the count variables.

Call $I$ exceptional if it is dependent or if its span contains an entry indexed outside $I$. All other terms agree with $P_0$. For an independent $I$ of size $h$, its span contains at most $b(2^h-1)$ indexed entries, since each list has distinct nonzero vectors. Hence the degree of its term is at most $b(2^h-1)$, while its unweighted coefficient norm is at most $(2p)^h$. The analogous term in $P_0$ has degree $h$. Writing $L_k=2^{k+1}$, we obtain
\begin{equation}\label{eq:except}
 \|P-P_0\|_{[k]}
 \le 2b^k\sum_{I\ {\rm exceptional}}(L_k p)^{|I|}.
\end{equation}

\topic{Counting the relations.}
Every exceptional $I$ contains a nonempty $B$ with $\sum_{e\in B}v_e=v_f$ for some $f\in E\setminus B$. For a dependent $I$, remove one element from a circuit. For an independent $I$, represent an outside entry in its span. Let $C_j$ count such $B$ of size $j$, each counted once. Summing over supersets costs at most $(1+L_k p)^{bn}\le\exp(b L_k\Lambda)$. Thus it suffices to bound $\sum_{j\ge1}(L_kp)^j C_j$.

For one list, $C_1=0$ and $C_2\le n^2\rho_x/2$ by the definition of $\rho_x$. For $j\ge3$, order the entries of $B$, relax distinctness and allow every point of $A$ in each position. The sum of $j$ independent uniform points must lie in a translate of $A$. The Fourier bound of Section~\ref{sec:max} is at most $\rho$ since the translation introduces only a sign and the Fourier power is $j+1\ge4$. Thus $C_j\le n^j\rho/j!$.

For two buckets all entries are distinct. The last two coordinates force $j$ odd and determine the target list. Hence $j\ge3$. There are at most $2^j$ ways of specifying the list labels of an ordered tuple, so $C_j\le 2^j n^j\rho/j!$. In both cases the factorial denominators give the desired estimates in \eqref{eq:except}.

\topic{Changing the reference law.}
In $P_0$, replace each $1+p(z_i-1)$ by $\exp(p(z_i-1))$. Submultiplicativity and the exponential series give error $O_k(p^2)$ per replacement, with all products of remaining factors of norm at most $\exp(O_k(b\Lambda))$. The planted list needs one additional Poisson factor of mean $p$, costing $O_k(p)$. The total $O_{k,\Lambda}(1/n)$ is absorbed since $\rho\ge\gamma_n\ge1/n$.
\end{proof}

\subsection{The histogram and the empty frequency}

Write $D_i=q_H(i)-\pi(i)$. Conditional on $H$, the two bucket loads are independent draws from $q_H$. Thus \eqref{eq:weighted} and its marginals give
\begin{equation}\label{eq:cov}
 \sum_{i,j}(1+i+j)^4|\E_H D_iD_j|\le C_\Lambda\rho .
\end{equation}
Indeed the matrix of expectations is
$\Law(K_1,K_2)-\pi\otimes\pi-(\E q_H-\pi)\otimes\pi-\pi\otimes(\E q_H-\pi)$.
Projecting onto either coordinate can only decrease the norm. By Cauchy--Schwarz,
\[
 4\E\TV(q_H,\pi)^2\le
   \Big(\sum_i(1+i)^{-2}\Big)\sum_i(1+i)^2\E D_i^2\le C'_\Lambda\rho.
\]
Since $\sum_iD_i=\sum_i iD_i=0$, we may replace $z^i$ in $\sum_iD_i z^i$ by $z^i-1+it$, of magnitude at most $\binom i2 t^2$. Squaring and using \eqref{eq:cov} gives
$\Var F_H(z)\le \E(F_H(z)-e^{-\lambda t})^2\le C_\Lambda t^4\rho$.

\topic{Pairs force fluctuations in the empty fraction.}
For $v\ne0$ write $m_v=|A\cap(A+v)|$. We claim
\begin{equation}\label{eq:variance}
 \Var_H F_H(z)\ \ge\
 \frac{(1-p)\lambda^3 t^4}{4}\,2^{-4\lambda t}\,(\rho-1/n).
\end{equation}
For $v\ne0$ and $w\in\F_2^d\setminus\{0\}$, the characters $(-1)^{w^\top Hv}$ are orthonormal as functions of $H$. Indeed the rank-one matrices $wv^\top$ are distinct over the binary field. Invertible changes of output coordinates preserve $F_H$, so take $w$ to be the last coordinate vector.

Average also over a uniform target $b$. Expose the first $d-1$ equations and let $S$ be the survivors. Use the last-row expansion in \eqref{eq:row} with $u=t/2$, multiplying by the character before averaging. The surviving terms are precisely the even subsets of $S$ with sum $v$, all positive. Retain only pairs. There are $m_v/2$ candidate pairs. Each survives with probability $(2p)^2$, and any other point survives conditionally with probability $2p$ since three distinct binary points are affinely independent. Jensen gives
\[
 \E_H[F_H(z)(-1)^{w^\top Hv}]
 \ge\frac{m_v}{2}(2p)^2(t/2)^2(1-t/2)^{2p(n-2)}
 \ge\frac{m_v}{2}p^2t^2\,2^{-2\lambda t}.
\]
Bessel's inequality over the $N-1$ choices of $w$ and the identity $\sum_{v\ne0}m_v^2=n^3\rho-n^2$ give \eqref{eq:variance}. For $n\ge2$, $\gamma_n\ge2/n$. At $z=0$, total variation dominates the discrepancy of the empty event, whose mean square dominates its variance. Together with Section~\ref{sec:pgf} this proves Theorem~\ref{th:empty}.

\topic{The second factorial moment.}
For comparison, pairwise independence gives an exact variance. With $(a)_j=a(a-1)\cdots(a-j+1)$,
\[
 M_H=\sum_i(i)_2 q_H(i)=p\sum_{v\ne0}m_v\one_{\{Hv=0\}},\qquad
 \Var M_H=(1-p)\lambda^3(\rho-1/n).
\]
Indeed, distinct nonzero binary vectors are linearly independent in pairs. Dividing \eqref{eq:variance} by $t^4$ gives equality in the limit $t\downarrow0$, by Taylor expansion at one.

\subsection{A converse at every planted point}

Return to $n=N$ and $\pi=\Pois(1)$. The first inequality in Lemma~\ref{lem:weighted} bounds the distance from above. We show that the first, third and fourth factorial moments detect the same quantities from below. Write $(a)_j=a(a-1)\cdots(a-j+1)$ and $W_i=\|\Law(Z_x)-\pi\|_{[i]}$. Every factorial moment of $\pi$ equals one. First, $\E Z_x=1-p$, so $W_4\ge p$.

For triples of distinct nonzero differences, dependence is exactly a zero sum. There are $N^2(\rho_x-\gamma_N)$ such ordered triples, by removing the $3N-2$ degenerate pairs as in \eqref{eq:circuit}. Each has rank two. Thus
\[
 \E(Z_x)_3=(N-1)_3p^3+(1-p)(\rho_x-\gamma_N).
\]
For quadruples, start with $N^3\rho$ ordered zero sums in $A+x$. At most $3N^2$ have a repetition, by the three pairings. At most $4N^2$ contain zero, by choosing its position and two other entries. Each remaining tuple has rank at most three, and every other tuple of distinct nonzero differences contributes at least $p^4$. Hence
\[
 \E(Z_x)_4\ge (N-1)_4p^4+(1-p)(\rho-7p).
\]
Since $(N-1)_j p^j=1-O_j(p)$, these inequalities and $W_4\ge p$ give $W_4\gtrsim\rho+\rho_x$. By H\"older's inequality and Lemma~\ref{lem:weighted},
\[
 W_4\le W_0^{1/5}W_5^{4/5},\qquad W_5\lesssim \rho+\rho_x .
\]
Thus $W_0\gtrsim\rho+\rho_x$. For the law with a random anchor, average the moment bounds \emph{before} taking absolute values. The first moment still detects $p$, the fourth detects $\rho$ up to $O(p)$, and convexity bounds the weighted norm of order five by $O(\rho)$. The same interpolation gives $\TV(\Law(Z_X),\pi)\asymp\rho$.

\topic{Returning to the singleton frequency.}
Equation~\eqref{eq:finiteupper} gives
$c_*\rho-O(p)\le b_N-\sigma(A)\le(\mathrm e-5/2)\rho$.
Theorem~\ref{th:first} gives $b_N-\sigma(A)\ge0$. Together with $p\le\rho/2$, these inequalities imply $\rho\asymp b_N-\sigma(A)+p$. Since $\rho_x\le\sqrt\rho$ and $b_N\to\mathrm e^{-1}$, the displayed bounds give all three convergences in Theorem~\ref{th:hashpois} when $\sigma(A)\to\mathrm e^{-1}$. Conversely the first two recover the isolation probability at zero competitors. For the third use boundedness and $\E_H q_H(1)=\sigma(A)$. This completes the proof.

\section{When singletons cease to certify Poisson occupancy}\label{sec:over}

\begin{proof}[Proof of Theorem~\ref{th:overload}]
Fix $\lambda_0>4$. We will work in dimension $d+C$ with $L=2^C$ a sufficiently large constant. Write $\lambda=n/N\to\lambda_0$. The two targets $\lambda e^{-\lambda}$ and $\lambda(1-p)^{n-1}$ have common limit $\lambda_0 e^{-\lambda_0}$.

\topic{Above the target.}
Choose a small fixed $\alpha=2^{-b}$ and start with a linear flat $F$ of size $\alpha N$. First give the other $m=n-\alpha N$ points independent uniform bucket labels independent of $H$. Write $u_N$ and $s_N$ for the empty and singleton probabilities of the flat alone. The combined expected singleton fraction is
\begin{equation}\label{eq:combined}
              s_N(1-p)^m+u_N mp(1-p)^{m-1}.
\end{equation}
The flat has energy one, so \eqref{eq:plane} gives
\[
 \liminf u_N\ge e^{-\alpha}+\alpha^3 2^{-2\alpha}/24 .
\]
Its occupied buckets are singletons exactly when the restriction is injective. Thus
\[
 s_N=\alpha\prod_{i=1}^{d-b}(1-\alpha 2^{-i})
 \ \longrightarrow\ \alpha(1-\alpha+\alpha^2/3+O(\alpha^3)).
\]
The quadratic coefficient is $\sum_{i<j}2^{-i-j}=1/3$, and the sum of the absolute coefficients of degree $j$ is bounded by $1/j!$. Subtracting $\lambda_0 e^{-\lambda_0}$ from the limiting lower bound for \eqref{eq:combined} gives at least
\[
 e^{-(\lambda_0-\alpha)}\alpha^3
 \left(\frac{(\lambda_0-\alpha)2^{-2\alpha}}{24}-\frac16+O(\alpha)\right).
\]
This is strictly positive for a sufficiently small fixed $\alpha$. The coefficient $4$ is the ratio of the leading singleton loss to the leading empty gain. Indeed, Theorem~\ref{th:allcircuits} gives the matching upper expansion for the latter. In $W(1)$ the four-circuit term tends to $\alpha^3/24$ and the remaining terms sum to at most $\sum_{s\ge6}\alpha^{s-1}/s!=O(\alpha^5)$.

Realize this strict inequality in the promised dimension. Draw the $m$ extra points independently and uniformly in the ambient space, initially allowing repetitions. Conditional on any surjective $H$ their labels have exactly the independent law used in \eqref{eq:combined}. The probability of a rank failure is at most $(N-1)/(LN)<1/L$, by a union bound over nonzero row combinations. Replace every extra point in $F$ or equal to an earlier extra point by a distinct unused point. This can be done before drawing $H$ when $L>\lambda_0+1$. The expected number replaced is at most
\[
       \frac{\alpha N m+\binom m2}{LN}\le\frac{\lambda^2 N}{2L}.
\]
Each replacement changes at most two singleton indicators. The total error in \eqref{eq:combined} is therefore at most $(1+\lambda^2)/L$. Fix $L$ large enough to preserve a positive margin. Some deterministic set now gives the required upper endpoint.

\topic{Below the target.}
Choose a uniform $n$-subset of the same $LN$ points and plant a uniform member. Its full ambient fiber contains at least $L$ points for every $H$. Conditional on the plant, all other members are sampled without replacement. The expected singleton fraction is at most
\[
 \lambda\frac{\binom{LN-L}{n-1}}{\binom{LN-1}{n-1}}
 \ \longrightarrow\ \lambda_0(1-\lambda_0/L)^{L-1}
 <\lambda_0 e^{-\lambda_0}.
\]
For the last inequality use $-\ln(1-x)>x/(1-x/2)$ for $0<x<1$, by differentiation, and $\lambda_0>2$. This supplies a deterministic lower endpoint.

\topic{Crossing and separation.}
Move between the two sets by single exchanges. The expected singleton fraction changes by at most $2/N$ at each step, so some set is within $2/N$ of the chosen target. For every set on this path, a full-rank matrix has no load above $L$, whereas a deficient matrix has empty fraction at least $1/2$. Hence the distance is always at least
\[
       \min\{\Pr[\Pois(\lambda)>L],\ 1/2-e^{-\lambda}\},
\]
bounded away from zero for fixed $\lambda_0,L$. The same argument applies to any sequence $n/N\to\lambda_0$.
\end{proof}

\topic{A finite distinction at load four.}
The independent singleton upper bound can already fail at $n=4N$, even though this by itself says nothing about the limiting histogram. Take two affine planes meeting at one point, with independent directions $e_1,e_2$ and $e_3,e_4$ through the origin. Pad their seven points by $n-7$ new basis vectors. Put $q=p/(1-p)$ and
\[
              R(S)=\Pr[b\notin H(S)]/(1-p)^{|S|}-1 .
\]
For an isolated even circuit of size $s$, $R=q^{s-1}$ by inclusion--exclusion, since only the full subset has rank below size. Independent additional lifted vectors do not change $R$. For the union, condition on the common point missing the target. The two planes then avoid independently with identical conditional probabilities, by symmetry over the nonzero targets. Thus $R(A)=(1+q^3)^2-1$. Removing the common point leaves a single six-circuit, while removing any other plane point leaves only one four-circuit. Since a singleton can be counted by deleting its unique point,
\[
 \frac{\E q_H(1)-\lambda(1-p)^{n-1}}{(1-p)^{n-1}}
 =\sum_{x\in A}R(A\setminus\{x\})-(n-\lambda)R(A)
 =q^5-3q^6>0
\]
for $N>4$. This excess vanishes as $N$ grows.

\section{Simple tabulation from one bucket to a minimum}\label{sec:tab}

Encode each key $x$ by the binary vector $e(x)$ supported on its $c$ position-character pairs. An infinite sequence of independent uniform matrix rows defines the hash, with values in the group $\mathbb G=\{0,1\}^{\mathbb N}$ under bitwise addition. Use product probability measure and identify strings with their real values in $[0,1]$, disregarding the null set of ambiguous expansions. All arguments use only the finitely many characters present in the keys and queries.

For $X$ of size $n$ use one of two vector sets
\[
 V=\{e(x):x\in X\}\quad\text{or}\quad
 V=\{e(x)+e(q):x\in X\},\qquad q\notin X .
\]
In the second case the entire vector of hash differences is independent of $h(q)$. Indeed, every difference has even parity in each position and $e(q)$ has odd parity. The differences can have dependencies among themselves. This distinction will matter when we condition on the query.

For a measurable $T\subseteq\mathbb G$ of measure $y$ put
\[
 P_V(T)=\Pr[Hv\notin T\text{ for every }v\in V],\qquad \mu=ny .
\]
We need targets contained in a zero prefix, the subgroup of strings whose first $r$ bits are zero, of measure $a=2^{-r}$ with $y\le a\le 2y$. This includes a fixed zero bucket, and also $T=y\oplus[0,y)$ by taking $y<a\le2y$ for $0<y<1$. Let $t_3$ count unordered triples of distinct vectors in $V$ with sum zero.

\begin{lemma}[Avoidance with a uniform tail bound]\label{lem:prefix}
For each fixed $c$ and integer $k\ge0$, for all the targets above,
\begin{equation}\label{eq:prefix}
 \big|P_V(T)-(1-y)^n\big|\le
   C_{c,k}(1+\mu)^{-k}\big(t_3 y^2+n^2y^3\big).
\end{equation}
\end{lemma}

The decay in $\mu$ permits integration without a logarithmic factor. We give the details, including the change in the moment bound when a circuit is forced to survive.

\subsection{Counts and conditional moments}

We use the even-tuple count of Dahlgaard, Knudsen, Rotenberg and Thorup \cite[Lemmas~2 and~3]{DKRT} and a conditional version of the moment argument underlying their Theorem~8. Here are direct proofs of the estimates we use. Write $c_j$ for the number of minimal zero sums of size $j$ in $V$. All vectors are distinct and nonzero. We have
\begin{equation}\label{eq:keycounts}
 c_j\le\frac{n^{j-1}}{j!},\qquad
 c_j\le\frac{(j+1)^{c(j+1)/2} n^{j/2}}{j!},\qquad
 \sum_w |V\cap(V+w)|^2\le3^c n^2 .
\end{equation}
The first count fixes the last vector by the other $j-1$. For the second, an even zero sum pairs the character occurrences in each position. For an odd zero sum of differences append the fixed query to the original keys before pairing. Odd zero sums of unshifted keys are impossible. Each prescribed pattern has at most $n^{j/2}$ ordered realizations. Indeed, give every pair a character variable, with query pairs fixed. Each free variable is read by two of the $j$ keys. The entropy of a uniform realization is at most half the sum of the key entropies, by the chain rule applied to the variables in a fixed order and the fact that conditioning reduces entropy. This is Shearer's inequality. There are at most $(j+1)^{c(j+1)/2}$ patterns. For ordered quadruples, allowing repetitions, there are just $3^c$ patterns. This gives the final bound and $\rho(V)\le 3^c/n$.

The same entropy argument works when each free variable is read at least twice. We record the resulting estimate with conditioning. Let $U$ be spanned by at most $b$ encoded keys or differences, for fixed $b$. Prescribe the restriction of the random linear map to $U$, either for a finite prefix or for its full bit string. Ignore the at most $2^b$ vectors in $V\cap U$. For the remaining vectors let $Z$ count hits on a target of measure $s$, allowing a fixed translate for each vector. With $m=|V\setminus U|$, for each fixed integer $j\ge1$,
\begin{equation}\label{eq:condmom}
        \E[(Z-ms)^{2j}\mid H|_U]\le C_{b,c,j}\sum_{h=1}^j(ns)^h .
\end{equation}
For a full restriction use a linear complement and independent random images for its basis, which specifies the conditional law directly.

Expand the centered moment. A tuple contributes zero if any one entry is outside the span of the others modulo $U$, by independence. Thus any position-character outside the supports of the fixed generators and the query occurs either zero times or at least twice. For each position, record occurrences of the bounded set of fixed symbols and the equality pattern of the remaining ones. There are $O_{b,c,j}(1)$ patterns, each with at most $n^j$ realizations by the preceding entropy argument. A tuple of rank $h$ modulo $U$ also has at most $O_{b,j}(n^h)$ choices, by choosing a basis and filling the other entries from its span plus $U$. The absolute value of the expected centered product is at most $2^{2j}s^h$. Indeed, omitting $l$ indicators in the expansion costs $s^l$ and lowers rank by at most $l$, and a basis has independent uniform images. Use the rank count for $h\le j$ and the pattern count for $h>j$, where $s^h\le s^j$. This proves \eqref{eq:condmom}.

Finally, any $m'$ distinct vectors in $V$ have rank at least $(m')^{1/c}-1$. At any position a basis of size $h$ can use at most $h$ different original characters besides the query character, and no linear combination introduces a new character. Thus $m'\le(h+1)^c$.

\subsection{Row exposure with a target inside a prefix}

\begin{proof}[Proof of Lemma~\ref{lem:prefix}]
Take $0<y<1$, the endpoints being immediate. For $0\le i\le r$ let $a_i=2^{-i}$ and let $S_i$ consist of the vectors with zero first $i$ output bits. Telescope
\[
              \E(1-y/a_i)^{|S_i|}
\]
from $i=0$ to $r$, then compare the final expression with true avoidance inside the prefix.

For $i<r$ set $\theta=y/a_i\le1/2$. As in \eqref{eq:row}, expand the next row using rejection signs, this time for a linear equation with zero target. Odd relations now have negative sign. The absolute increment is at most the conditional probability that an independent $\theta$-sample of $S_i$ is nonempty and sums to zero, averaged over $S_i$. Draw this sample in two steps. Retain each entry at rate $2\theta$ to form $D_i$, then take a uniform subset. Given $D_i$, the probability is $2^{-\rk D_i}-2^{-|D_i|}$.

At $i=r$ put $D_r=S_r$. Conditional on the prefix, avoidance agrees exactly with independent thinning if $D_r$ is independent. Otherwise both conditional probabilities are at most $2^{-\rk D_r}$, by restricting to a basis and using $y/a_r\ge1/2$. Thus each step, including the terminal comparison, costs at most
\begin{equation}\label{eq:rankcost}
 \E[\one_{\{D_i\ {\rm dependent}\}}2^{-\rk D_i}]
 \le\sum_{C\ {\rm circuit}}\Pr[C\subseteq D_i]\,
                          \E[2^{-\rk D_i}\mid C\subseteq D_i].
\end{equation}
For $|C|=j$, its inclusion probability is $a_i^{j-1}(2y/a_i)^j$ at $i<r$ and $a_r^{j-1}$ at $i=r$. Since $\sum_{i<r}1/a_i<1/a_r$, their sum is at most $3(2y)^{j-1}$.

\topic{Short circuits.}
For $j=3,4$ the conditional expectation in \eqref{eq:rankcost} is $O_{c,k}((1+\mu)^{-k})$. To see this for large $\mu$, condition on the zero prefix on the span of $C$. The thinning choices for $C$ are independent of all other choices. Apply \eqref{eq:condmom} with $s=a_i$ and moment order $2k$ (or a larger even order). Here $m\ge n-16$ and $na_i\ge\mu$. Markov's inequality for the centered moment gives at least $na_i/3$ survivors outside the span except with probability $O_{c,k}((1+\mu)^{-k})$. At a nonterminal row independent thinning then leaves at least $\mu/4$ vectors except with exponentially small probability by the binomial lower tail. At the terminal row no thinning is needed. The rank bound makes $2^{-\rk D_i}\le 2^{1-(\mu/4)^{1/c}}$ on this event. Bounded $\mu$ only changes the constant. Since $c_3=t_3$ and $c_4=O_c(n^2)$, the short circuits give \eqref{eq:prefix}.

\topic{Long circuits and large loads.}
Let $\eta=1/(40(c+k+2))$. For $\mu\le n^\eta$ the remaining cost is bounded by $3\sum_{j\ge5} c_j(2y)^{j-1}$. Up to $j\le20n^\eta$, use the second bound in \eqref{eq:keycounts}, dropping $j!$ and using $(j+1)^{c(j+1)/2}\le(21n^\eta)^{cj}$. This part is at most
\[
 C\min\{\mu^4,1\}\, n\sum_{j\ge5}
             (C_c n^{-1/2+(c+1)\eta})^j
 \le O_c(n^{-11/8})\min\{\mu^4,1\}
\]
for large $n$. Above the cutoff the first bound gives a tail of $\sum (2\mu)^{j-1}/j!$, exponentially small in $n^\eta$ with the same factor $\min\{\mu^4,1\}$, by $j!\ge(j/e)^j$. Both bounds are absorbed by $(1+\mu)^{-k}\mu^3/n$, since $k\eta<1/40$.

If $\mu>n^\eta$, apply \eqref{eq:condmom} with $U=0$, $s=y$ and $j>k+1/\eta$ directly to the hit count. Avoidance has probability $O_{c,j}(\mu^{-j})$ and $(1-y)^n\le e^{-\mu}$. This again suffices. For bounded $n$, \eqref{eq:rankcost} and the circuit count absorb all terms of size at least four into $O_{c,k}(n^2 y^3)$ by increasing the constant.
\end{proof}

\subsection{The leading correction for a query}

For independent uniform $U_1,U_2$ in a positive-measure target $T$ write
$\tau(T)=\Pr[U_1+U_2\in T]$. Unlike Lemma~\ref{lem:prefix}, the next estimate allows any measurable target.

\begin{lemma}[The triangle term]\label{lem:triangle}
For $n\ge2$, $y>0$ and $\mu=ny\le\Lambda$,
\[
 P_V(T)=(1-y)^n-t_3y^2(1-y)^{n-2}\tau(T)+O_{c,\Lambda}(n^2y^3).
\]
\end{lemma}
\begin{proof}
Group inclusion--exclusion by the greedy scan in \eqref{eq:scan}, this time using the vectors of $V$ without lifting. For an independent $I$ its term is
\[
 (-y)^{|I|}\Pr[Hv\notin T\ \forall v\in R(I)\mid Hv\in T\ \forall v\in I].
\]
Indeed, summing over the additional indices in $R(I)$ enforces their avoidance. The vectors in $I$ have conditionally independent uniform labels in $T$.

Each triangle gives a broken pair, unique since its third vector is the sum of the other two. Let $b(I)$ count broken pairs in $I$. Replace the conditional factor by $1-b(I)\tau(T)$ and sum over \emph{all} subsets $I$, including dependent ones. The result is the two main terms in the statement. On an independent $I$ with no larger broken circuit and at most one broken pair the replacement is exact. For every $I$ the absolute error in the factor, using zero as the original factor for dependent sets, is at most a constant times
\[
 \one_{\{I\ {\rm dependent}\}}+\one_{\{I\ {\rm contains\ a\ broken\ circuit\ of\ size}\ \ge3\}}
     +\binom{b(I)}2 .
\]
To sum with weights $y^{|I|}$, supersets cost at most $e^\Lambda$. Complete triangles contribute at most $t_3 y^3$ before that factor. By the Fourier count in Section~\ref{sec:max}, $c_j\le n^{j-1}\rho(V)/j!$ for $j\ge4$. Hence complete or broken larger circuits cost $O_\Lambda(\rho(V)\mu^3)$.

For the graph of broken pairs the degree $d_v$ is at most $|V\cap(V+v)|$, since a neighbor determines the third point of a triangle through $v$. Thus $\sum_v d_v^2\le3^c n^2$ and $2t_3=\sum_v d_v=O_c(n^{3/2})$. Overlapping pairs of edges cost at most $y^3\sum_v d_v^2$ and disjoint pairs at most $y^4t_3^2$. Together these bounds are $O_{c,\Lambda}(n^2y^3)$.
\end{proof}

\topic{Which triples occur?}
Unshifted key vectors have no triangles. For differences from a query, rename the query character zero in each position. Each active position of a triangle has one zero and two identical nonzero characters. Group active positions by which of the three keys has the zero. If one group is empty, one key and the pattern determine the whole triangle, giving $O_c(n)$ possibilities. In particular for $c=2$ the triple consists of $(i,0),(0,j),(i,j)$ and $t_3\le n$.

For three characters, if all groups are nonempty, the keys have the form
\begin{equation}\label{eq:trianglefamily}
             (i,j,0),\qquad(i,0,k),\qquad(0,j,k)
                  \qquad(i,j,k\ne0).
\end{equation}
With $n_{12},n_{13},n_{23}$ keys of the respective types the entropy argument of \eqref{eq:keycounts} gives at most $\sqrt{n_{12}n_{13}n_{23}}\le(n/3)^{3/2}$ triples. Taking all three types with indices in $[s]$, $s=\lfloor\sqrt{n/3}\rfloor$, gives $s^3$ triples. Pad to $n$ with fresh symbols. Thus the largest $t_3$ for $c=3$ is $(n/3)^{3/2}+O(n)$. Setting surplus characters to zero gives $\Theta_c(n^{3/2})$ for every fixed $c\ge3$.

\subsection{Occupied buckets and query buckets}

The expected empty fraction equals the probability that the zero bucket is empty, by output translation invariance of simple tabulation. For the unshifted keys use $y=1/N$ and $t_3=0$ in Lemma~\ref{lem:prefix}. With Theorem~\ref{th:pgf} this gives, for any fixed integer $k\ge0$,
\begin{equation}\label{eq:tabimage}
 0\le N(1-(1-p)^n)-\E|h(X)|
 \le C_{c,k}\frac{\lambda^2}{(1+\lambda)^k}.
\end{equation}
Taking $k=3$ gives relative error $O_c(1/n)$ over all loads, since $1-(1-p)^n\ge1-e^{-\lambda}$. For a matching example at fixed positive load with $c\ge2$, use a square grid of side $\lfloor\sqrt n\rfloor$ in two characters, fix all others, and pad with fresh keys. Its $\Theta(n^2)$ rectangles are affine four-circuits. By \eqref{eq:plane} they give a deficit bounded below by a positive constant. Moreover, for any key set at bounded positive load, \eqref{eq:keycounts} and Theorem~\ref{th:empty} give $\E\TV(q_H,\pi_\lambda)^2\asymp_{c,\ell,\Lambda}1/n$.

For the distinguished bucket $h(q)$ use differences and the zero prefix as target, so $\tau(T)=1$. Let $P_*=1-(1-p)^n$. At bounded load,
\begin{equation}\label{eq:query}
 \Pr[h(q)\in h(X)]-P_*=t_3p^2(1-p)^{n-2}+O_{c,\Lambda}(n^2p^3).
\end{equation}
Here $h$ denotes the first $d$ bits. At fixed positive limiting load the worst absolute error is $\Theta_{c,\lambda}(n^{-1/2})$ for $c\ge3$. For $c=3$ the largest signed excess is $\lambda^2 e^{-\lambda}/(3\sqrt{3n})+O_\Lambda(1/n)$.

For $c=2$ the worst absolute error is $\Theta(1/n)$. To see the lower bound, take $\lfloor n/3\rfloor$ triples $(i,0),(0,i),(i,i)$ with distinct $i\ne0$ and query $(0,0)$. In differences, the three labels of a block are $U_i,V_i,U_i+V_i$ for independent uniform labels, independent between blocks. The table entries at character zero can be fixed first. Add at most two independent keys using fresh characters. The exact avoidance probability is
\[
              (1-p)^n\left(1-\frac{p^2}{(1-p)^2}\right)^{\lfloor n/3\rfloor}.
\]
Thus there is positive excess of order $1/n$ also for two characters.

\begin{corollary}[Partitioned Bloom filters]\label{cor:bloom}
In the model of \cite[Corollary~2.1]{AT}, use $k$ independent simple tabulation hashes in separate arrays of $N$ bits on the same key set. At fixed positive limiting load the false-positive probability for a fixed absent query is $(1+o(1))P_*^k$ uniformly over inputs if and only if $k=o(n)$ for $c=2$, or $k=o(\sqrt n)$ for fixed $c\ge3$.
\end{corollary}
\begin{proof}
Independence raises the one-array ratio to the $k$th power. The preceding upper bounds apply since $P_*$ stays bounded away from zero. The examples give positive excess of the corresponding orders at every large length, proving necessity.
\end{proof}

\subsection{The sharp minwise error}

For the rest of the section $h$ denotes the full bit string. In the difference model set $T_y=y\oplus[0,y)$, where $\oplus$ denotes bitwise addition. Conditioning on $h(q)=y$, the probability that $q$ precedes all keys of $X$ is $P_V(T_y)$. Ties have probability zero. The independent reference integrates to $1/(n+1)$. By Lemma~\ref{lem:prefix} with $k=6$,
\[
 \left|(n+1)\Pr[h(q)<\min h(X)]-1\right|
 \le C_c\int_0^n\frac{t_3 u^2/n^2+u^3/n}{(1+u)^6}\,du
 =O_c(t_3/n^2+1/n).
\]
This proves both upper bounds in Theorem~\ref{th:tab}. A single character gives fully independent labels.

\topic{Three or more characters.}
For \eqref{eq:trianglefamily}, $t_3\ge c_0 n^{3/2}$ for an absolute $c_0>0$. On any fixed interval $0<u=ny\le R$, Lemma~\ref{lem:triangle} gives a nonpositive main correction and an integrated relative remainder $O_{c,R}(1/n)$. A fixed fraction of the main correction persists. Choose a dyadic $a$ with $2\le na<4$ and take $3a/4\le y<a$. Then $T_y$ occupies at least three quarters of a subgroup of measure $a$. Each translate by its own element intersects it in measure at least $2y-a$, so $\tau(T_y)\ge2-a/y\ge2/3$. This interval has $u$-length at least $1/2$ inside $[1,4]$. There $(1-y)^{n-2}$ is bounded below by an absolute positive constant for large $n$. The integrated relative loss on $[0,R]$, for $R\ge4$, is therefore at least $c_1/\sqrt n-O_{c,R}(1/n)$ with $c_1>0$ independent of $R$. The integral bound above on $u>R$ is at most $\epsilon_R/\sqrt n$ with $\epsilon_R\to0$. Fix $R$ large enough and then let $n$ grow.

\topic{Two characters.}
Use the independent triples from the query example, with $m=\lfloor n/3\rfloor$. One block avoids $T_y$ with probability
\[
 B_y=1-3y+3y^2-y^2\tau(T_y)=(1-y)^3+y^2(y-\tau(T_y)).
\]
On the same interval $3a/4\le y<a$ this is below $(1-y)^3$ by at least $y^2/2$ for large $n$. Since $B_y\ge1-3y$, the difference of the $m$th powers, times the padding factor $(1-y)^{n-3m}$, is at least a constant times $my^2$. This yields relative loss $\Omega(1/n)$ after integration. Any positive correction elsewhere is bounded by $my^3(1-y)^{m-1}$ since $B_y\le1-y$. Its integral times $n+1$ is $O(n^{-2})$. This proves sharpness and completes Theorem~\ref{th:tab}.

For strict comparisons using $b$ output bits, the relative error changes by at most $(n+1)n2^{-b}$ by pairwise independence and a union bound over ties with the query. In particular $2^b\ge n^4$ preserves the sharp orders.

\section{Permutations under two independent projections}
\label{sec:perm}

Write $h_x(u)=f(x+u)+f(x)$ and
\[
     a_x=\Pr_{u,v\gets V}[h_x(u+v)=h_x(u)+h_x(v)],\qquad
     \alpha=\E_x a_x,\qquad \eta=\max_x a_x .
\]
Thus $\alpha$ is the probability that a uniform parallelogram maps to a parallelogram. Both degenerate and nondegenerate choices are included.

\begin{lemma}\label{lem:affine}
For absolute constants $c,C>0$,
\[
                \agr(f)^4\le\alpha\le\eta,\qquad
                \agr(f)\ge c\eta^C .
\]
For a one-way permutation all three probabilities are negligible.
\end{lemma}
\begin{proof}
Let $S$ be an agreement set with an affine map. Any parallelogram contained in $S$ is preserved. By Cauchy--Schwarz the probability of this event is
$\E_u(\E_x\one_S(x)\one_S(x+u))^2\ge(|S|/M)^4$.
Apply the approximate homomorphism theorem of Gowers, Green, Manners and Tao \cite[Corollary 1.5]{GGMT} to $h_x$ at a maximizing $x$, with test threshold $\eta/2$. Translating the resulting agreement back gives the second bound.

The inversion argument of Corollary~\ref{cor:owp} gives negligible affine agreement for one-way permutations, so both $\eta$ and $\alpha$ are negligible as well.
\end{proof}

\subsection{Energy in a random label coset}

For each coset $C$ of $K$ let $A_C=f^{-1}(C)$, of size $D$. For a planted $x$ write $A_{K,x}=A_{f(x)+K}$. We need an estimate uniform even in the choice of the plant.

\begin{lemma}\label{lem:transfer}
For every permutation and $x$, as $d,w$ grow,
\[
             \E_K\rho(A_{K,x})=\alpha+O(D^{-1}+W^{-1}) .
\]
\end{lemma}
\begin{proof}
Set $b=f(x)$ and $g=f^{-1}$. Sample three independent uniform vectors $u_i$ of $K$ and put $y_i=b+u_i$. The test for the energy of $A_{K,x}$ asks whether
\[
             v=f\big(g(y_1)+g(y_2)+g(y_3)\big)+b\ \in K .
\]
The $u_i$ are linearly independent except with probability at most $7/D$. Conditional on linear independence they form a uniform independent frame in $V$, and $K$ is uniform among spaces containing their span. When $v$ is outside this span, the chance of membership is $(D-8)/(M-8)=O(1/W)$.

It remains to check membership in the span. In this test replace the frame by three unrestricted independent uniform vectors of $V$ at cost at most $7/M$. The event $v=u_1+u_2+u_3$ has probability $\alpha$ because $g(y_i)$ are independent uniform points. For each of the seven proper subsums, fixing all variables except an omitted $u_i$ determines at most one value of it by bijectivity. The total extra probability is at most $7/M$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:pois}]
A uniform $w$-space $U$ can be replaced by the kernel of a uniform $d\times m$ matrix $H$ at total variation cost at most $(D-1)/M$. Indeed this bounds the rank failure probability, and conditional on full rank the kernel is uniform. Thus
\[
       \sigma_f=\E_{K,C}\sigma(A_C)+O(1/W)
\]
for a uniform coset $C$ of $K$. Such a coset is obtained by drawing $x$ uniformly and taking $f(x)+K$. Average Theorem~\ref{th:extreme} and apply Lemma~\ref{lem:transfer}. Since $\kappa_d=\kappa+O(1/D)$, this gives the stated bounds.

If $\sigma_f\to\kappa$ then $\alpha\to1$. Apply \eqref{eq:rigid} to the graph in $V^2$. An affine $m$-space sharing more than $M/2$ points with the graph must project onto both copies of $V$, since each proper affine image has size at most $M/2$. It is therefore the graph of an affine permutation. Conversely, agreement tending to one eventually uses invertible affine maps. Changing $o(M)$ graph points changes at most $o(M)$ singleton cells. For an affine permutation $f$, each $A_C$ is always an affine $d$-space, giving the lower limit.

If $\sigma_f\to1/\mathrm e$ then $\alpha\to0$, hence $\agr(f_m)\to0$ by Lemma~\ref{lem:affine}. Conversely vanishing agreement gives $\alpha\to0$. Put $\Delta=\alpha+D^{-1}+W^{-1}$ and let $q_{U,K}$ be the cell histogram. We claim
\[
 \sup_x\TV(\Law(N_x),\Pois(1))\lesssim\sqrt\Delta,\qquad
 \E_{U,K}\TV(q_{U,K},\Pois(1))^2\lesssim\Delta .
\]
First label cells by $(Hx,f(x)+K)$, including all $DW$ labels even if $H$ has deficient rank. At a fixed $x$, condition on $K$ and apply Theorem~\ref{th:hashpois} to $A_{K,x}$. The conditional distance is $O(\sqrt{\rho(A_{K,x})})$. Convexity of total variation, Cauchy--Schwarz and Lemma~\ref{lem:transfer} give the first bound uniformly in $x$.

For the second, with one common $H$ the histogram of all cells is the average of the bucket histograms on $A_C$ over the cosets $C$ of $K$. The squared distance is convex. Thus its expectation is at most a constant times $\E_{K,C}\rho(A_C)=O(\Delta)$ by Theorem~\ref{th:hashpois} and Lemma~\ref{lem:transfer}. Independence across cosets is unnecessary. Conditioning $H$ on full rank costs $O(1/W)$ in either bound. This proves items 3--5 under item 1. Conversely each of items 3--5 implies item 2 by taking the singleton frequency.

Finally a uniform random permutation has $\E\alpha=O(1/M)$. Degenerate parallelograms cost $O(1/M)$, and for four distinct inputs the last image must match one prescribed value given the first three. Thus deterministic examples attaining the upper limit exist. Link them to affine permutations by transpositions, each changing at most four singleton indicators. As in Theorem~\ref{th:extreme} this realizes every intermediate limit.
\end{proof}

\topic{A local diagnostic.}
The third factorial moment also has a direct finite expression. Write $L_*=(M-1)(M-2)$, $C_*=(M-1)(M-2)(M-3)$ and $A_*=M^2a_x-(3M-2)$. For $m\ge3$ set
\[
        p_i=\prod_{j=0}^{i-1}\frac{W-2^j}{M-2^j},
        \qquad q_i=\prod_{j=0}^{i-1}\frac{D-2^j}{M-2^j}.
\]
These are the probabilities that $U,K$ contain a fixed $i$-space, respectively, by counting independent frames. An ordered triple of distinct nonzero differences has rank two exactly when it sums to zero. There are $L_*$ such triples on each side of $h_x$, with $A_*$ in their intersection by removing degenerate pairs from the test for $a_x$. Consequently
\begin{align*}
 \E(N_x)_3
   &=A_*p_2q_2+(L_*-A_*)(p_2q_3+p_3q_2)+(C_*-2L_*+A_*)p_3q_3\\
   &=1+a_x+O(D^{-1}+W^{-1}).
\end{align*}
For an affine permutation this tends to two. For a one-way permutation it tends to one uniformly in $x$.

\section{Finite pools and modular pruning}\label{sec:finitepool}

The previous sections fix the mask family, linear hashing, and ask how well it isolates. Here we fix the pool and optimize over all masks. A candidate pool has $M$ points and an unknown nonempty witness set $S$. A randomized mask $R\subseteq[M]$ succeeds when $|R\cap S|\not\equiv0\pmod 3$, so that a modulus-three count detects the witness set. The limiting value $\theta_3$ of this game and its primal--dual certificate are due to \cite{count}. We recall the certificate with a complete proof and determine the first correction for a finite pool.

\subsection{The finite-pool theorem}

For an integer \(M\ge1\), define
\begin{equation}\label{fp-eq:game}
v_{3,M}
=\max_{\nu\in\calP(2^{[M]})}
 \min_{\varnothing\ne S\subseteq[M]}
 \Pr_{R\sim\nu}\bigl[|R\cap S|\not\equiv0\pmod3\bigr].
\end{equation}
The mask distribution is chosen before the nonempty subset \(S\).
We use the falling-factorial convention
\((m)_s=m(m-1)\cdots(m-s+1)\), with \((m)_0=1\).
By averaging over permutations, it suffices to consider exchangeable
mask distributions. Conditional on \(|R|=k\), such a mask is a uniform
\(k\)-subset. Write
\[
F_{M,j}(k/M)
=\Pr\bigl[\hg(M,k,j)\not\equiv0\pmod3\bigr],
\qquad 1\le j\le M.
\]
Here \(\hg(M,k,j)\) counts marked points in a uniform \(j\)-sample
from a population of \(M\) points, \(k\) of them marked.
For comparison put
\[
f_j(t)=\Pr[\operatorname{Bin}(j,t)\not\equiv0\pmod3],
\qquad
\theta_3=\sup_{\mu\in\calP([0,1])}\inf_{j\ge1}\int f_j\,d\mu.
\]
Section~\ref{fp-sec:certificate} recalls the exact certificate from
\cite{count}. It has primal measure
\(\mu_*=\alpha\delta_a+\beta\delta_b+\gamma\delta_1\)
and positive dual weights \(\lambda_j\) on \(J=\{1,3,4,6\}\). Define
\begin{equation}\label{fp-eq:h}
h_j(t)=-\frac{t(1-t)}2 f_j''(t).
\end{equation}

\begin{theorem}[Exact first-order correction]\label{fp-th:main}
With the constants specified in Section~\ref{fp-sec:certificate},
\begin{equation}\label{fp-eq:main}
\boxed{\displaystyle
v_{3,M}=\theta_3+\frac{c_3}{M}+O(M^{-2}),\qquad
c_3=\sum_{j\in J}\lambda_j\int h_j(t)\,d\mu_*(t).
}
\end{equation}
The error constant is independent of \(M\). The coefficient is strictly
positive and has the explicit expression
\begin{align}
c_3
={}&\kappa(a-b)^2\bigl[
 \alpha a(1-a)^2(a+2u-2)
 +\beta b(1-b)^2(b+2u-2)\bigr]\label{fp-eq:c-positive}\\
={}&0.0272361068985749356377669656669572260\ldots.\nonumber
\end{align}
In particular, \(\lim_{M\to\infty}M(v_{3,M}-\theta_3)=c_3\).
\end{theorem}

The earlier finite-pool estimate in \cite{count} gives
\[
0\le v_{3,M}-\theta_3
\le\frac{3\lambda_3+6\lambda_4+15\lambda_6}{M}
=\frac{6.4011780635\ldots}{M}.
\]
Theorem~\ref{fp-th:main} identifies the exact leading coefficient and gives
a quadratic remainder.
The parameter \(M\) is the cardinality of a finite universe. The theorem
concerns this subset game. Implementing these masks on an implicitly
represented witness set requires separate analysis. Corollary~\ref{fp-cor:inverse} inverts the expansion.

\begin{corollary}[Finite universes at a prescribed excess]\label{fp-cor:inverse}
Let
\[
M_3(\varepsilon)=\min\{M\ge1:v_{3,M}\le\theta_3+\varepsilon\}.
\]
Then \(M_3(\varepsilon)=c_3/\varepsilon+O(1)\) as
\(\varepsilon\downarrow0\).
\end{corollary}
\begin{proof}
Restriction of a mask on \([M+1]\) to \([M]\) shows
\(v_{3,M+1}\le v_{3,M}\).
Theorem~\ref{fp-th:main} provides two-sided bounds
\(\theta_3+c_3/M\pm C/M^2\) for all sufficiently large \(M\).
Substituting \(M=c_3/\varepsilon+K\), with \(K\) a sufficiently large
positive or negative fixed constant, brackets the crossing within a
bounded number of integers.
Positivity of \(c_3\), monotonicity and the lower bound imply
\(M_3(\varepsilon)\to\infty\).
\end{proof}

\subsection{The exact limiting certificate}\label{fp-sec:certificate}

Let \(u\) be the unique root in
\[
1.363423817555<u<1.363423817556
\]
of \(P(u)=12u^6-63u^4+84u^3-16u^2-40u+12\).
The endpoints have opposite signs and \(P'(u)>80\) throughout this
interval. Define
\begin{align*}
v&=\frac{u(2u^2+u-4)}{2(3-u)},&
a&=\frac{u-\sqrt{u^2-4v}}2,&
b&=\frac{u+\sqrt{u^2-4v}}2,\\
\theta&=\frac{3u(u+1)(2u^2+u-4)}
                  {6u^4+5u^3-6u^2-6},&
\kappa&=\frac{\theta}{2(u-1)v^2}.
\end{align*}
Set
\begin{align*}
\alpha&=\frac{b-(b+1/3)\theta}{(a-b)(a-1)},&
\beta&=\frac{a-(a+1/3)\theta}{(b-a)(b-1)},&
\gamma&=1-\alpha-\beta,\\
\lambda_6&=\frac{\kappa}{18},&
\lambda_4&=\frac{\kappa(-6u^2+8u-1+4v)}6,\\
\lambda_1&=\theta-\lambda_4,&
\lambda_3&=1-\theta-\lambda_6.
\end{align*}
Numerically,
\[
\begin{array}{c|c@{\qquad}c|c}
a&0.5620059945575418499\ldots&
b&0.8014178229976890840\ldots\\
\alpha&0.6829164480550300502\ldots&
\beta&0.2907829456476518881\ldots\\
\gamma&0.0263006062973180617\ldots&
\theta&0.6431423791519856178\ldots .
\end{array}
\]

\begin{proposition}[Primal--dual certificate]\label{fp-prop:certificate}
The measures just defined are probability measures with positive weights.
They satisfy
\[
\int f_j\,d\mu_*=\theta\quad(j\in J),
\qquad
\inf_{j\notin J}\left(\int f_j\,d\mu_*-\theta\right)>0.
\]
Writing \(G(t)=\sum_{j\in J}\lambda_jf_j(t)\), the exact identity
\begin{equation}\label{fp-eq:factor}
\theta-G(t)
=\kappa(1-t)(t+2u-2)(t-a)^2(t-b)^2
\end{equation}
holds. Consequently \(\theta_3=\theta\), and there is \(c_0>0\) such that
\begin{equation}\label{fp-eq:quadratic-gap}
\theta-G(t)\ge c_0\dist(t,\{a,b,1\})^2
\qquad(0\le t\le1).
\end{equation}
\end{proposition}

\begin{proof}
The four polynomials are
\begin{align*}
f_1(t)&=t,& f_3(t)&=3t-3t^2,\\
f_4(t)&=4t-6t^2+3t^4,&
f_6(t)&=6t-15t^2+45t^4-54t^5+18t^6.
\end{align*}
Substitution and reduction modulo \(P(u)\) prove \eqref{fp-eq:factor}.
The formulas for \(\lambda_1,\lambda_3\) give \(\sum_j\lambda_j=1\).
Rational interval evaluation gives
\[
\begin{array}{c|cc}
 &\text{strict lower bound}&\text{strict upper bound}\\\midrule
\lambda_1&0.239350&0.239351\\
\lambda_3&0.114536&0.114537\\
\lambda_4&0.403791&0.403793\\
\lambda_6&0.242321&0.242322\\
a&0.5620&0.5621\\
b&0.8014&0.8015\\
\alpha&0.6828&0.69\\
\beta&0.2906&0.30\\
\gamma&0.0262&0.0270\\
\theta&0.6431&0.6432 .
\end{array}
\]
All finite decimals in this proof denote rational bounds.
The primal mass formulas prescribe moments
\(m_0=1\), \(m_1=\theta\), and \(m_2=2\theta/3\).
Since the support consists of roots of \((x-1)(x^2-ux+v)\),
\[
m_{r+3}=(u+1)m_{r+2}-(u+v)m_{r+1}+vm_r.
\]
It follows that \(g_1=g_3=g_4=\theta\), where \(g_j=\int f_j\,d\mu_*\).
The remaining active equality follows from
\[
g_6-\theta
=\frac{3u(2u^2+u-4)P(u)}
       {2(u-3)(6u^4+5u^3-6u^2-6)}=0.
\]
For the inactive indices, put
\[
B_k(l,h)=\sum_{\substack{0\le r\le k\\3\nmid r}}
          \binom kr l^r(1-h)^{k-r}.
\]
For \(l\le t\le h\), \(f_k(t)\ge B_k(l,h)\). Evaluating the rational bound
\[
0.6828 B_k(0.5620,0.5621)
+0.2906 B_k(0.8014,0.8015)
+0.0262\one_{\{3\nmid k\}}
\]
gives
\[
\begin{array}{c|rrrrrrr}
k&2&5&7&8&9&10&11\\\midrule
10^4g_k>&8570&6966&6597&6855&6538&6667&6742 .
\end{array}
\]
For \(k\ge12\), let \(\omega=e^{2\pi i/3}\). The identity
\[
f_k(t)=\frac23-\frac23\operatorname{Re}(1-t+t\omega)^k
\]
and \(|1-a+a\omega|<0.52\), \(|1-b+b\omega|<0.73\) imply
\[
g_k\ge\frac23\bigl(0.973-0.69(0.52)^{12}
                              -0.30(0.73)^{12}\bigr)>0.6439.
\]
Thus, for example, \(g_j\ge\theta+1/2000\) for every \(j\notin J\).
The nonnegative dual factorization and the primal inequalities now prove
\(\theta_3=\theta\). The zeros at \(a,b\) are quadratic with positive
coefficients, while the zero at \(1\) is linear with positive one-sided
coefficient. Compactness away from these points proves
\eqref{fp-eq:quadratic-gap}.
\end{proof}

\subsection{Exchangeable masks with controlled tails}\label{fp-sec:mask}

Throughout this section, \(\omega=e^{2\pi i/3}\).

The finite game contains all subset sizes \(1,\ldots,M\).
A fixed-size mask can have a deterministic residue on \(S=[M]\).
The construction below supplies the uniform estimate needed for the
lower bound.

\begin{lemma}[Hypergeometric cancellation]\label{fp-lem:cancellation}
Let \(0<\eta\le1/2\), let \(N,s,k\) be integers with
\(N\ge8/\eta\) and \(0\le s,k\le N\), and suppose
\(\eta N\le k\le(1-\eta)N\). For \(X\sim\hg(N,k,s)\),
\[
\left|\E\omega^X\right|
\le \exp\left(-\frac{\eta^3}{16}\min(s,N-s)\right).
\]
\end{lemma}
\begin{proof}
Put \(m=\min(s,N-s)\). Uniformly permute the population, form \(m\)
disjoint pairs, and choose one member from every pair with an independent
fair coin. If \(s>N/2\), also choose all unpaired points.
Permutation symmetry makes the resulting subset uniform of size \(s\).

Conditional on the pairs, a mixed pair contributes a factor
\((1+\omega)/2\) of modulus \(1/2\). A homogeneous pair contributes
a factor of modulus one. If \(D\) counts mixed pairs, the modulus of
the characteristic function is at most \(\E2^{-D}\).
Consider the first
\[
r=\min\left(m,\left\lfloor\eta N/4\right\rfloor\right)
\]
pairs. Before each is drawn, at least \(\eta N/2\) marked and
\(\eta N/2\) unmarked points remain. Its conditional probability of
being mixed is at least \(\eta^2/2\), for every previous history.
Iterated expectation gives
\(\E2^{-D}\le(1-\eta^2/4)^r\le e^{-\eta^2r/4}\).
Since \(N\ge8/\eta\) and \(m\le N/2\), \(r\ge\eta m/4\).
\end{proof}

\begin{theorem}[Bounded-variance exchangeable masks]\label{fp-th:mask}
Fix a compact interval \(I\subset(0,1)\) and \(\varepsilon>0\).
There are constants \(L,J_0,M_0\) such that, for every \(M\ge M_0\)
and \(t\in I\), there is an exchangeable mask \(R_{M,t}\) satisfying
\[
\E|R_{M,t}|=Mt,\qquad \Var(|R_{M,t}|)\le(L+1)/4.
\]
For all \(J_0\le |S|\le M\) and all residues \(r\) modulo three,
\begin{equation}\label{fp-eq:tail}
\left|\Pr[|R_{M,t}\cap S|\equiv r\pmod3]-\frac13\right|
\le\varepsilon.
\end{equation}
For every fixed \(j\ge1\), uniformly in \(t\in I\),
\begin{equation}\label{fp-eq:fixedj}
\Pr[|R_{M,t}\cap S|\not\equiv0\pmod3]
=f_j(t)+\frac{h_j(t)}M+O_{j,L}(M^{-2}),\qquad |S|=j.
\end{equation}
These assertions remain uniform for densities \(t=t_0+O(M^{-1})\) in \(I\).
\end{theorem}

\begin{proof}
Write \(\delta=\min_{t\in I}\min(t,1-t)>0\), and initially allow any
integer \(L\le M/4\). Set \(N=M-L\).
Choose a uniform \(L\)-subset \(U\) of \([M]\).
On \(U\), retain points independently with probability \(t\).
On its complement, retain a uniform \(B\)-subset, where
\[
B=\lfloor Nt\rfloor+\xi,\qquad
\xi\sim\operatorname{Bernoulli}(Nt-\lfloor Nt\rfloor).
\]
The construction is exchangeable. Its size is
\(K=B+\operatorname{Bin}(L,t)\), with independent summands. Thus
\(\E K=Mt\) and \(\Var K\le(L+1)/4\).

For a fixed \(j\)-subset \(S\), put \(A=|U\cap S|\).
Conditional on \(A,B\), the core intersection is hypergeometric and
independent of the Bernoulli choices on the reserve. Therefore
\[
\E\omega^{|R_{M,t}\cap S|}
=\E\left[(1-t+t\omega)^A
          \E\omega^{\hg(N,B,j-A)}\right].
\]
For sufficiently large \(N\), every possible \(B\) satisfies
\(B/N\in[\delta/2,1-\delta/2]\).

If \(j\le M/2\), Markov's inequality and \(\E A=jL/M\) give
\(\Pr(A>j/2)\le2L/M\). On the complementary event,
\(\min(j-A,N-j+A)\ge j/2\).
Lemma~\ref{fp-lem:cancellation} implies
\begin{equation}\label{fp-eq:tail-small}
\left|\E\omega^{|R_{M,t}\cap S|}\right|
\le e^{-c_\delta j}+\frac{2L}{M},
\qquad c_\delta=\frac{\delta^3}{256}.
\end{equation}
If \(j\ge M/2\), expose the reserve positions sequentially.
At every step the conditional probability of lying in \(S\) is at least
\(1/4\). Put
\[
q_*=\sqrt{1-3\delta(1-\delta)}<1,\qquad
b_\delta=\frac{1-q_*}{4}.
\]
Iterated expectation yields
\begin{equation}\label{fp-eq:tail-large}
\left|\E\omega^{|R_{M,t}\cap S|}\right|
\le\E q_*^A\le e^{-b_\delta L}.
\end{equation}
Choose the constant \(L\), then the constant \(J_0\), sufficiently large,
and finally \(M_0\) sufficiently large. Equations
\eqref{fp-eq:tail-small}--\eqref{fp-eq:tail-large} and Fourier inversion on
\(\mathbb Z/3\mathbb Z\) give \eqref{fp-eq:tail}.

For a deterministic mask size \(k\), put \(x=k/M\).
For fixed \(r\),
\begin{equation}\label{fp-eq:falling}
\frac{(k)_r}{(M)_r}
=x^r-\frac{\binom r2}{M}x^{r-1}(1-x)+O_r(M^{-2})
\end{equation}
uniformly for \(0\le k\le M\). The correction is zero for \(r=0,1\).
The generating function identity
\[
\E z^{\hg(M,k,j)}
=\sum_{r=0}^j\binom jr(z-1)^r\frac{(k)_r}{(M)_r}
\]
and the roots-of-unity filter now give
\begin{equation}\label{fp-eq:hg-expansion}
F_{M,j}(x)=f_j(x)+\frac{h_j(x)}M+O_j(M^{-2}).
\end{equation}
If more generally \(\E K=Mt\) and \(\Var K=V\), Taylor's theorem for
the fixed polynomials \(f_j,h_j\) yields
\begin{equation}\label{fp-eq:variance-expansion}
\E F_{M,j}(K/M)
=f_j(t)+\frac{h_j(t)}M+O_j\left(\frac{1+V}{M^2}\right).
\end{equation}
The expected linear Taylor terms vanish. Apply this with
\(V\le(L+1)/4\).
\end{proof}

\topic{Remark.}
Taking \(L=\lceil\log(M+1)\rceil\) gives \(\Var K=O(\log M)\) and
convergence of all residue probabilities to \(1/3\), uniformly over
\(j\ge J_M\) for every \(J_M\to\infty\).
For the finite-game expansion, the fixed positive slack in
Proposition~\ref{fp-prop:certificate} allows a constant \(L\).
This preserves the \(O(M^{-2})\) remainder.

\subsection{Proof of the first-order correction}\label{fp-sec:perturbation}

Set
\[
\bar h_j=\int h_j\,d\mu_*,
\qquad H(t)=\sum_{j\in J}\lambda_jh_j(t),
\qquad c=\sum_{j\in J}\lambda_j\bar h_j=\int H\,d\mu_*.
\]

\topic{The upper bound.}

Choose \(\eta_6=0\) and solve
\begin{equation}\label{fp-eq:dual-linear}
\sum_{j\in\{1,3,4\}}\eta_j f_j(r)=c-H(r),
\qquad r\in\{a,b,1\}.
\end{equation}
The coefficient matrix has determinant
\[
9ab(a-1)(a-b)(b-1)(a+b+1)\ne0.
\]
Integrating \eqref{fp-eq:dual-linear} against \(\mu_*\) gives
\(\theta\sum_j\eta_j=c-\int H\,d\mu_*=0\).
Hence \(\lambda_j+\eta_j/M\) is a probability distribution with positive
weights for all sufficiently large \(M\).

Let the dual player choose \(j\in J\) with these probabilities, then
choose a uniform \(j\)-subset \(S\).
For any fixed mask of size \(k\), put \(x=k/M\).
Equation~\eqref{fp-eq:hg-expansion} gives its payoff
\[
G(x)+\frac{R(x)}M+O(M^{-2}),\qquad
R(x)=H(x)+\sum_{j\in J}\eta_jf_j(x).
\]
By construction \(R(a)=R(b)=R(1)=c\). Since \(R\) is a polynomial,
\[
|R(x)-c|\le C_1\dist(x,\{a,b,1\}).
\]
Put \(d(x)=\dist(x,\{a,b,1\})\).
Using \eqref{fp-eq:quadratic-gap} and completing the square gives
\[
G(x)+\frac{R(x)}M
\le\theta+\frac cM-c_0d(x)^2+\frac{C_1d(x)}M
\le\theta+\frac cM+\frac{C_1^2}{4c_0M^2}.
\]
This dual bound holds against every mask distribution. Therefore
\begin{equation}\label{fp-eq:upper}
v_{3,M}\le\theta+\frac cM+O(M^{-2}).
\end{equation}

\topic{The lower bound.}

Keep \(b\) and the endpoint \(1\) fixed, and perturb
\[
\alpha_M=\alpha+\frac{x}{M},\quad
\beta_M=\beta+\frac{y}{M},\quad
\gamma_M=\gamma-\frac{x+y}{M},\quad
a_M=a+\frac{z}{M}.
\]
For \(j=1,3,4\), solve
\begin{equation}\label{fp-eq:primal-linear}
x(f_j(a)-f_j(1))
+y(f_j(b)-f_j(1))
+\alpha z f_j'(a)=c-\bar h_j.
\end{equation}
The coefficient matrix has determinant
\[
9\alpha(a-1)^2(a-b)^2(b-1)(2a+b+1)\ne0.
\]
The same equation then holds for \(j=6\).
Indeed the \(\lambda\)-weighted sum of its left side is
\[
x(G(a)-G(1))+y(G(b)-G(1))+\alpha zG'(a)=0.
\]
The weighted sum of its right side is zero by the definition of \(c\).
Since \(\lambda_6>0\), the fourth equation follows from the first three.

For sufficiently large \(M\), all perturbed masses are positive and
\(a_M\in(0,1)\).
Use the mask of Theorem~\ref{fp-th:mask} at density \(a_M\) with probability
\(\alpha_M\), at density \(b\) with probability \(\beta_M\), and the
full mask \([M]\) with probability \(\gamma_M\).
For every fixed \(j\), its success probability is
\begin{align*}
\int f_j\,d\mu_*+\frac1M\bigl[
x(f_j(a)-f_j(1))+y(f_j(b)-f_j(1))
+\alpha zf_j'(a)+\bar h_j\bigr]+O_j(M^{-2}).
\end{align*}
For active \(j\), this equals \(\theta+c/M+O(M^{-2})\).

For all remaining subset sizes, the interior mass has tail margin
\[
\Delta=\frac23(\alpha+\beta)-\theta
=0.005990549983135\ldots>0.
\]
Choose the error in Theorem~\ref{fp-th:mask} small enough that for
\(j\ge J_0\) the two interior masks alone contribute at least
\(\theta+\Delta/2\), for all sufficiently large \(M\).
The endpoint mask contributes a nonnegative amount.
Increase \(J_0\) so that \(J\subset[1,J_0)\).
For the finitely many inactive \(j<J_0\), the uniform strict slack in
Proposition~\ref{fp-prop:certificate} persists under the perturbation.
Thus the minimum over all \(1\le j\le M\) is at least
\(\theta+c/M-O(M^{-2})\). Together with \eqref{fp-eq:upper}, this proves
the expansion.

\topic{The exact coefficient.}

Since \(H(t)=-t(1-t)G''(t)/2\), twice differentiating
\eqref{fp-eq:factor} at the contacts gives
\begin{align*}
H(a)&=\kappa a(1-a)^2(a+2u-2)(a-b)^2,\\
H(b)&=\kappa b(1-b)^2(b+2u-2)(a-b)^2,\qquad H(1)=0.
\end{align*}
This proves \eqref{fp-eq:c-positive} and positivity.
Moment reduction also gives
\[
\boxed{\displaystyle
c=\frac{6u(u+1)(5u^2-u-8)(2u^4-u^3-15u^2+18u-3)}
{(u-1)(6u^4+5u^3-6u^2-6)^2}.}
\]
For example, the active equalities give \(m_4=\theta/3\), and the
support polynomial gives
\[
m_3=v+\left(\frac{2-u}{3}-v\right)\theta.
\]
Expanding \(\int t(1-t)^2(t+2u-2)\,d\mu_*\) reduces it to
\(\theta(-2u^2+6u-3)/3+2(2-u)v(\theta-1)\), proving the formula.
Exact rational interval evaluation certifies
\begin{gather*}
0.027236106898574935637766965666957226043568127<c,\\
c<0.027236106898574935637766965666957226043568128.
\end{gather*}

\section{Singleton stability beyond unit load}\label{sec:singstab}

For a uniform binary linear map, the expected singleton fraction determines Poisson occupancy at every fixed positive load up to \(31/10\). We prove a quantitative lower bound for the singleton deficit by differentiating the row-exposure formula and averaging conditional moments over affine planes. The proof uses five cubic polynomials, certified by finite rational inequalities. For independent affine flats we reach load four. The same bound holds for a fixed number of large flats whose direction spaces have pairwise intersections of size \(o(N)\), together with any remainder of additive energy \(o(N^3)\). At four an explicit family rules out any general lower bound by a fixed positive multiple of \(\rho^\beta\) with \(\beta<3/2\), where \(\rho\) is normalized additive energy. The unrestricted interval \((31/10,4]\) remains open.

\subsection{The singleton deficit}
Let \(A\subseteq\F_2^r\) contain \(n\ge1\) distinct points. Choose a uniform
\(d\times r\) binary matrix \(H\) and an independent uniform target
\(b\in\F_2^d\). Write \(N=2^d\), \(p=N^{-1}\), \(\lambda=np\), and
\[
 K=|\{x\in A:Hx=b\}|,\qquad
 q_H(j)=N^{-1}|\{b:|A\cap H^{-1}(b)|=j\}|.
\]
Thus \(\Pr(K=j)=\E q_H(j)\). Define
\[
 \rho(A)=n^{-3}|\{(x,y,z,w)\in A^4:x+y+z+w=0\}|,\quad
 \Delta(A)=np(1-p)^{n-1}-\E q_H(1).
\]
The benchmark in \(\Delta\) is the exact singleton probability under
independent hashing. Let \(a_s\) count affine circuits of size \(s\)
in \(A\), namely minimal nonempty zero sums of the lifts \((x,1)\).
Set \(W_s=a_s p^{s-1}\). All circuit sizes are even and at least four.
The four-circuits are precisely the affine planes in \(A\), and
\begin{equation}\label{ss-eq:plane}
 W_4=\frac{\lambda^3}{24}
 \left(\rho(A)-\frac{3n-2}{n^2}\right).
\end{equation}
Indeed \(3n^2-2n\) ordered zero-sum quadruples have a repeated entry
and every plane has \(24\) orderings.

\begin{theorem}[Singleton stability through load \(31/10\)]\label{ss-th:main}
Put \(\lambda_*=31/10\). There is an absolute constant \(C\) such that, for
every \(n\le\lambda_* N\) and every ambient dimension,
\begin{equation}\label{ss-eq:main}
 \boxed{\displaystyle \Delta(A)\ge 10^{-4}W_4-C/N.}
\end{equation}
In particular, if \(N\to\infty\) and \(n/N\to\lambda_0\in(0,\lambda_*]\), then
\begin{equation}\label{ss-eq:limit}
 \lambda_0e^{-\lambda_0}-\E q_H(1)
 \ \ge\ \frac{\lambda_0^3}{240000}\rho(A)-o(1).
\end{equation}
\end{theorem}

\noindent
For a uniformly chosen point of \(A\), the isolation probability is
\(\sigma(A)=\E q_H(1)/\lambda\). Thus \eqref{ss-eq:limit} also bounds
\(e^{-\lambda_0}-\sigma(A)\) from below by
\(\lambda_0^2\rho(A)/240000-o(1)\). The error in
\eqref{ss-eq:main} leaves open the exact finite maximum above load one.

\begin{corollary}\label{ss-cor:equiv}
At every fixed limiting load \(\lambda_0\in(0,31/10]\), the following
conditions are equivalent as \(N\to\infty\).
\begin{enumerate}
\item \(\E q_H(1)\to\lambda_0e^{-\lambda_0}\).
\item \(\rho(A)\to0\).
\item \(\E\|q_H-\Pois(\lambda_0)\|_{\TV}\to0\).
\item \(\E q_H(0)\to e^{-\lambda_0}\).
\end{enumerate}
\end{corollary}
The new implication is \(1\Rightarrow2\) above unit load.
The equivalence of the last three conditions holds at every fixed
positive load by Theorem~\ref{th:empty}. Section~\ref{ss-sec:moments}
includes a short proof for completeness. Theorem~\ref{th:overload} gives
counterexamples to \(1\Rightarrow2\) for every \(\lambda_0>4\).
We first prove Theorem~\ref{ss-th:main} with \(n=\lfloor\lambda_* N\rfloor\).
Adding independent points will then give the entire interval.

\subsection{Differentiating the row expansion}
Write \(S_i\) for the points satisfying the first \(i\) equations of
\(Hx=b\), so \(S_0=A\). For \(0\le i\le d\), put
\[
 P_i(t)=\E(1-2^ipt)^{|S_i|}.
\]
At a step \(i<d\) write \(D=N2^{-i}\), \(a=D/N\) and \(u=1/D\).
Thus \(D\) runs through \(N,N/2,\ldots,2\). The row expansion
of Section~\ref{sec:pgf} is
\begin{equation}\label{ss-eq:row}
 P_{i+1}(t)-P_i(t)=
 \E\!\!\sum_{\substack{\varnothing\ne J\subseteq S_i\\
                      \sum_{x\in J}(x,1)=0}}
 (ut)^{|J|}(1-ut)^{|S_i|-|J|}.
\end{equation}
Indeed, for \(x\in S_i\) the next factor is \(1-ut+ut\epsilon_x\),
where \(\epsilon_x=-1\) if the next equation holds and \(+1\) otherwise.
A product of these signs has expectation zero unless the lifts sum to
zero, in which case its expectation is one. Expanding the product gives
\eqref{ss-eq:row}. Since \(P_d(t)=\E(1-t)^K\) and \(P_0(t)=(1-pt)^n\),
\[
 \Pr(K=0)\ge (1-p)^n,\qquad P_d'(1)-P_0'(1)=\Delta(A).
\]
The derivative need not be termwise nonnegative. For \(m\ge0\) an
integer, \(X\sim\operatorname{Bin}(m,u)\), and \([t]_+=\max(t,0)\), set
\begin{align*}
 g_s(m,u)&=\left(s-\frac{um}{1-u}\right)(1-u)^m,\\
 B_s(m,u)&=\sum_{\substack{4\le x\le m\\ x\ {\rm even}}}
 \frac{\Pr(X=x)}{m-x+1}
 \left[\frac{um-x}{1-u}-s\right]_+,\qquad
 G_s(m,u)=g_s(m,u)-\tfrac12 B_s(m,u).
\end{align*}
Let \(\E_{s,D}\) average over a uniform size-\(s\) circuit \(C\) of
\(A\), then over the exposed rows conditional on \(C\subseteq S_i\).
In this expectation \(m=|S_i|-s\). Terms with \(a_s=0\) are omitted.

\begin{lemma}\label{ss-lem:charge}
For every \(A\),
\begin{equation}\label{ss-eq:charge}
 \Delta(A)\ge
 \sum_{D=2,4,\ldots,N}\frac1D
 \sum_{s=4,6,\ldots} W_s\,\E_{s,D}G_s(m,1/D),
\end{equation}
where the outer sum runs over powers of two.
\end{lemma}
\begin{proof}
Fix \(S_i\). A circuit \(C\subseteq S_i\) of size \(s\) contributes
\(u^s g_s(m,u)\) to the derivative. If a nonminimal \(J\) in
\eqref{ss-eq:row} contains \(C\), then \(J\setminus C\) is itself a
nonempty zero sum, hence contains another circuit. Charge half of
each negative derivative's magnitude to each circuit it contains.
The total charge covers that magnitude, and we may discard the
positive derivatives of nonminimal sets.

For a given \(C\), the remainder \(J\setminus C\) has even size
\(x\ge4\). At most \(\binom{m}{x-1}/x=\binom{m}{x}/(m-x+1)\)
such remainders exist. Deleting a point determines it uniquely from
the others, and each remainder allows \(x\) deletions. The negative
part of a summand's derivative has magnitude
\[
 u^{s+x}(1-u)^{m-x}
 \left[\frac{um-x}{1-u}-s\right]_+.
\]
Thus the charge per circuit is at most \(u^s B_s(m,u)/2\).
The lifts of the points of \(C\) have rank \(s-1\), so
\(\Pr(C\subseteq S_i)=a^{s-1}\). Now use
\(a_s a^{s-1}u^s=W_s/D\) and sum over the rows.
\end{proof}

\subsection{A moment inequality averaged over planes}\label{ss-sec:plane}
Throughout this section \(n=\lfloor\lambda_* N\rfloor\). Define
\[
 m_h=|A\cap(A+h)|,\qquad
 R=\frac{\sum_h m_h^3}{n\sum_h m_h^2},\qquad Q=a_4.
\]
Here \(m_0=n\), \(\sum_h m_h^2=n^3\rho(A)\), and \(0\le R\le1\).
The same parameter \(R\) will appear in both the second and third
moments. This allows us to remove it by a single linear combination.

\begin{lemma}\label{ss-lem:moment}
For any fixed power of two \(D\ge2\), put
\(\mu=\lambda_* D\), \(z=m-\mu\), and \(v=5+4\mu/3\). Uniformly in \(A\),
\begin{align}
 W_4\E_{4,D}z&=O_D(N^{-1}),\label{ss-eq:first}\\
 W_4\E_{4,D}\big[z^2(v-z)\big]&\ge
 W_4\mu(v-1)-O_D(N^{-1}).\label{ss-eq:third}
\end{align}
\end{lemma}

\begin{proof}
Fix a plane \(P=x+V\) in \(A\). Conditioning on \(P\subseteq S_i\)
forces the first \(i\) rows to vanish on \(V\) and determines their
target at \(x\). After translation by \(x\), the map on the quotient
by \(V\) is uniform. Let \(b_w\) count the points of \(A+x\) in
a nonzero coset \(w\) of \(V\). Then \(b_w\le4\), \(\sum_w b_w=n-4\)
and
\[
 m=\sum_w b_w I_w,\qquad
 I_w=\one\{w\text{ maps to zero}\}.
\]
The \(I_w\) have mean \(a=D/N\) and are pairwise independent.
Three distinct nonzero vectors are dependent precisely when their
sum vanishes. Let \(T_P\) count ordered triples of points in distinct
nonzero cosets summing to zero in the quotient. With
\(\bar\mu=a(n-4)\), the exact conditional moments are
\begin{align*}
 \E[m\mid P]&=\bar\mu,\qquad
 \Var(m\mid P)=a(1-a)\sum_w b_w^2,\\
 \E[(m-\bar\mu)^3\mid P]
 &=a(1-a)(1-2a)\sum_w b_w^3+a^2(1-a)T_P.
\end{align*}
In the last line a dependent triple has joint success probability
\(a^2\), giving centered product \(a^2-a^3\).

For each plane the pairs in common nonzero cosets give
\[
 \sum_w b_w^2=n-4+\sum_{h\in V\setminus\{0\}}(m_h-4).
\]
For \(h\ne0\), the number of planes with direction \(h\) is
\(\binom{m_h/2}{2}\), by selecting two different unordered pairs of
difference \(h\). Summing over all planes gives
\begin{align}
 \sum_P\sum_w b_w^2
 &= Q(n-4)+\sum_{h\ne0}\binom{m_h/2}{2}(m_h-4)\notag\\
 &= Qn(1+3R)+O(n^3).\label{ss-eq:pairs}
\end{align}
Indeed the leading term of the sum is \(\sum_h m_h^3/8\). Restoring
\(h=0\) and the lower powers costs \(O(n^3)\), and
\(\sum_h m_h^2=24Q+3n^2-2n\).
Since \(b^3\le b+5b(b-1)\) for \(0\le b\le4\), we also obtain
\begin{equation}\label{ss-eq:mult}
 \sum_P\sum_w b_w^3\le Qn(1+15R)+O(n^3).
\end{equation}

For \(y\in A\), let \(Q_y\) count planes through \(y\), and let
\(t_y\) count ordered triples of points of \(A\) summing to \(y\).
Then
\[
 t_y=\sum_{w\in A}m_{y+w}=6Q_y+3n-2,\qquad
 \sum_{y\in A}t_y^2\le n\sum_{y,w\in A}m_{y+w}^2=n\sum_h m_h^3.
\]
A triple counted by \(T_P\) sums to a point of \(P\) in the original
coordinates. Consequently
\begin{equation}\label{ss-eq:triple}
 \sum_P T_P \le \sum_{y\in A}Q_yt_y
 \le \frac{n}{6}\sum_h m_h^3
 =4Qn^2R+O(n^4).
\end{equation}

Multiply the moment sums by \(p^3\), so the average is weighted by
\(W_4=Qp^3\) throughout. This avoids any lower bound on \(Q\).
Since \(\bar\mu=\mu+O_D(N^{-1})\) and \(W_4=O(1)\),
\eqref{ss-eq:first} follows. Substitution of
\eqref{ss-eq:pairs}--\eqref{ss-eq:triple} gives, for sufficiently large \(N\),
\begin{align*}
 W_4\E_{4,D} z^2
 &=W_4\mu(1+3R)+O_D(N^{-1}),\\
 W_4\E_{4,D} z^3
 &\le W_4\big[\mu(1+15R)+4\mu^2R\big]+O_D(N^{-1}).
\end{align*}
For example the error terms from \eqref{ss-eq:mult} and \eqref{ss-eq:triple}
are \(O(p^3an^3+p^3a^2n^4)=O_D(N^{-1})\).
The shift of center contributes \(O_D(N^{-1})\) by the variance
bound. Finally \(3v=15+4\mu\) cancels \(R\), proving
\eqref{ss-eq:third}.
\end{proof}

\subsection{Lower bounds for the row contributions}
Write \(y=mu/(1-u)\) and \(\eta=-(1-u)\ln(1-u)/u\). Here \(mu\)
denotes the product of \(m\) and \(u\). We will use
\begin{equation}\label{ss-eq:scalar}
 g_s=(s-y)e^{-\eta y}\ge-\frac{e^{-1-\eta s}}{\eta},
 \qquad 0\le \tfrac12 B_s\le\frac{u}{8s(1-u)^2}.
\end{equation}
The first bound follows by minimizing over \(y\ge0\). For the second,
let \(Z=mu-X\) and \(L=s(1-u)\). On the support of \((Z-L)_+\)
we have \(m-X+1\ge m(1-u)\). For \(m>0\), use
\((Z-L)_+\le Z^2/(4L)\) and \(\E Z^2=mu(1-u)\). The case \(m=0\)
is immediate. In particular, \(G_s\ge-2\), since \(u\le1/2\),
\(\eta\ge1-u\) and \(s\ge4\).

\subsubsection*{The last five rows}
For \(D=2,4,8,16,32\), use \(\mu,v,z\) from Lemma~\ref{ss-lem:moment}.
Define
\[
 L_D(m)=A_D+B_D z+C_D z^2(v-z)
\]
by interpolation of \(G_4(m,1/D)\) at the three integers in each row
below. Here \(B_D\) denotes a polynomial coefficient, distinct from
the two-argument function \(B_s(m,u)\).
\begin{center}
\begin{tabular}{rcr}
\toprule
 \(D\)& Interpolation nodes & Lower bound for \(A_D+C_D\mu(v-1)\)\\
\midrule
 2  & \(4,5,14\)   & \(-0.02266405\)\\
 4  & \(10,11,23\) & \(0.02004210\)\\
 8  & \(22,23,41\) & \(0.03359690\)\\
 16 & \(46,47,77\) & \(0.03795884\)\\
 32 & \(96,97,147\)& \(0.03948405\)\\
\bottomrule
\end{tabular}
\end{center}
The finite rational checks for each row are
\begin{align*}
 &B_D<0,\qquad C_D>0,\qquad 16D-\mu>v,\qquad L_D(16D)<-2,\\
 &L_D(m)\le G_4(m,1/D)\qquad (m=0,1,\ldots,16D).
\end{align*}
For \(z>v\) the cubic is decreasing. Thus \eqref{ss-eq:scalar} extends
the last inequality to every integer \(m\ge0\).

\topic{Reproducing the certificate.}
All decimal bounds in the proof denote exact rationals. To check
the table and inequalities, use
\begin{equation}\label{ss-eq:rat}
 \frac{B_s(m,1/D)}2=
 \sum_{\substack{x\ge4\ {\rm even}\\ Dx<m-s(D-1)}}
 \frac{\binom{m+1}{x}(D-1)^{m-x}[m-Dx-s(D-1)]}
 {2(D-1)(m+1)D^m}.
\end{equation}
Use \(g_s(m,1/D)=(s-m/(D-1))((D-1)/D)^m\).
Solve the three linear equations with rows \((1,z,z^2(v-z))\) and
right sides \(g_4-B_4/2\) at the displayed nodes. Compare at all
integers in the specified ranges by clearing denominators. The
ancillary file \texttt{check\_singleton\_range.py} performs these
operations and verifies the bounds on the longer circuits below.
Only the diagnostic printout uses floating point.

Since \(C_D>0\), Lemma~\ref{ss-lem:moment} and the weighted sum of the
table yield
\begin{equation}\label{ss-eq:last}
 \sum_{D=2,4,8,16,32}\frac{W_4}D\,\E_{4,D}G_4(m,1/D)
 \ge 0.001484\,W_4-O(N^{-1}).
\end{equation}

\subsubsection*{All earlier rows}
For \(D\ge64\), let \(x_*=(31/10)(64/63)\) and \(f(y)=(4-y)e^{-y}\).
Conditional on any surviving plane, \(\E y=a(n-4)/(D-1)\le x_*\).
We claim
\begin{equation}\label{ss-eq:tangent}
 G_4(m,1/D)\ge f(x_*)+f'(x_*)(y-x_*).
\end{equation}
When \(y\le4\) the charge is zero and \(\eta\le1\), so \(g_4\ge f(y)\).
The function \(f\) is convex on \([0,4]\). When \(y>4\) the tangent
is decreasing and its value at four is
\(-(4-x_*)^2e^{-x_*}<-0.03\).
By \eqref{ss-eq:scalar} with \(\eta\ge63/64\), the left side is at least
\[
 -\frac{64}{63}e^{-1-4(63/64)}
 -\frac{1/64}{32(63/64)^2}>-0.009 .
\]
This proves \eqref{ss-eq:tangent}. Its expectation is at least
\(f(x_*)>0.036\). The latter inequality follows by bounding the
series for \(e^{x_*}\) from degree 18 onward by a geometric series of
ratio \(x_*/19\).
Summing \(1/D\) over the powers of two from \(64\) to \(N\) gives
\(1/32-1/N\). Together with \eqref{ss-eq:last} this proves
\begin{equation}\label{ss-eq:planes}
 \sum_D\frac{W_4}D\,\E_{4,D}G_4(m,1/D)
 \ge 0.002609\,W_4-O(N^{-1}).
\end{equation}

\subsubsection*{Circuits of size six and larger}
For fixed \(m,u\), \(G_s\) is nondecreasing in \(s\).
We will use the following uniform bounds for all \(s\ge6\).
\begin{equation}\label{ss-eq:long}
 G_s(m,1/D)\ge
 \begin{cases}
 -0.008 & D=2,\\
 -0.005 & D\ge4.
 \end{cases}
\end{equation}
For \(D=2,4\), check \(G_6\) by \eqref{ss-eq:rat} at integers
\(0\le m<M_D\), where \(M_2=1024\) and \(M_4=1600\).
For \(m\ge M_D\), \(g_6\ge-0.0001\), by direct substitution at \(M_D\)
and monotonicity beyond that point. In the argument for \eqref{ss-eq:scalar},
using \(\E Z_+=\tfrac12\E|Z|\le\tfrac12\sqrt{mu(1-u)}\) gives
\[
 \tfrac12 B_s\le\frac{\sqrt{u}}{4(1-u)^{3/2}\sqrt m}.
\]
For \(D=4\) this suffices. For \(D=2\), only even \(X\) contribute,
and this improves the displayed bound by a factor of two. Indeed,
for \(m\ge3\), the fair binomial conditioned on even parity has
mean \(m/2\) and variance \(m/4\), by evaluating \((1+t)^m\) and
its first two derivatives at \(t=-1\). Apply the same absolute-moment
bound conditionally and multiply by \(1/2\). This gives
\(B_s/2\le1/(4\sqrt m)\).
For \(D\ge8\) we have \(\eta\ge7\ln(8/7)\) by monotonicity in \(u\)
and \(\eta\ge7/8\). Thus the total possible loss by \eqref{ss-eq:scalar} is
\[
 \frac87(7/8)^{42}e^{-1}+\frac{1/8}{48(7/8)^2}<0.005 .
\]
This proves \eqref{ss-eq:long}. Summing with weights \(1/D\) gives a
loss of at most \(0.0065\,W_s\) per size \(s\ge6\).

For the total weight, put
\(\phi(\xi)=n^{-1}\sum_{x\in A}(-1)^{\xi\cdot x}\).
For every even \(s\ge4\), character orthogonality gives
\begin{equation}\label{ss-eq:fourier}
 s!a_s\le |\{(x_1,\dots,x_s)\in A^s:\textstyle\sum_j x_j=0\}|
 =2^{-r}n^s\sum_\xi\phi(\xi)^s\le n^{s-1}\rho(A).
\end{equation}
The last inequality uses \(\phi^s\le\phi^4\).
By \eqref{ss-eq:plane},
\[
 \sum_{\substack{s\ge6\\s\ {\rm even}}} W_s
 \le \big(W_4+O(N^{-1})\big)
 \sum_{\substack{s\ge6\\s\ {\rm even}}}\frac{24\lambda_*^{s-4}}{s!}
 \le 0.382\,W_4+O(N^{-1}).
\]
The tail starting at \(s=20\) is bounded by the geometric series
with ratio \(\lambda_*^2/(21\cdot22)\).

\subsubsection*{Finishing the unrestricted bound}
\begin{proof}[Proof of Theorem~\ref{ss-th:main}]
At \(n=\lfloor\lambda_* N\rfloor\), Lemma~\ref{ss-lem:charge},
\eqref{ss-eq:planes} and \eqref{ss-eq:long} yield
\[
 \Delta(A)\ge
 \big(0.002609-0.0065\cdot0.382\big)W_4-O(N^{-1})
 =0.000126\,W_4-O(N^{-1}).
\]
Increasing the absolute error constant covers the finitely many
small \(N\) excluded along the way.

For smaller \(n\), adjoin \(k=\lfloor\lambda_* N\rfloor-n\)
new coordinate vectors in a direct summand to obtain \(A^+\).
No plane is created. The new points contribute a binomial
\(\operatorname{Bin}(k,p)\) independent of the old load, since their images
are independent uniforms even conditional on the old map and target.
Thus, for \(k>0\) and \(N\ge2\),
\begin{align*}
 \Delta(A^+)
 &=(1-p)^k\Delta(A)
   -kp(1-p)^{k-1}\big[\Pr(K=0)-(1-p)^n\big]\\
 &\le (1-p)^k\Delta(A).
\end{align*}
Here we used \eqref{ss-eq:row} at \(t=1\).
Since \((1-p)^{-k}=O(1)\), division proves \eqref{ss-eq:main}.
For \(n/N\to\lambda_*\) from above, remove \(o(N)\) points to meet the
bound. Each deletion changes the singleton fraction by at most
\(1/N\) and removes at most \(O(n^2)\) planes, so the changes to
the singleton fraction and \(W_4\) are \(o(1)\). Equation
\eqref{ss-eq:limit} now follows from \eqref{ss-eq:plane} and
\(np(1-p)^{n-1}\to\lambda_0e^{-\lambda_0}\).
\end{proof}

\subsection{From the energy to a single random histogram}\label{ss-sec:moments}
\begin{proof}[Proof of Corollary~\ref{ss-cor:equiv}]
Theorem~\ref{ss-th:main} proves \(1\Rightarrow2\). For the other
implications we may assume any fixed limiting load \(\lambda_0>0\).

Suppose \(\rho(A)\to0\). Take two independent uniform targets
\(b_1,b_2\) with the same matrix \(H\), and write \(K_1,K_2\) for
their loads. Consider a joint falling factorial moment of fixed
orders \(h_1,h_2\), and put \(h=h_1+h_2\). Its tuples have distinct
points within each target group. Lift the points to \((x,e_j)\),
where \(e_1,e_2\) are two distinct coordinate vectors.
All \(h\) lifts are distinct, and the probability of all equations
is \(p^\ell\) if the lifts have rank \(\ell\).

There are \(O_h(n^\ell\rho(A))\) tuples of rank \(\ell<h\).
To see this, fix basis positions and specify the linear combinations
for all remaining positions. There are only \(O_h(1)\) specifications.
A nonbasis lift must be a sum of an odd number \(t\) of basis lifts
by the tag coordinates, and \(t\ge3\) by distinctness. Ignoring
further constraints, the \(t\) underlying points must sum to a point
of \(A\). Equation \eqref{ss-eq:fourier} at \(s=t+1\) allows at most
\(n^t\rho(A)\) choices. This proves the count.

Replacing every probability by \(p^h\) therefore costs \(O_h(\rho(A))\)
at bounded load. The resulting moment is
\((n)_{h_1}(n)_{h_2}p^h\to\lambda_0^h\). The limiting moments
determine the law since independent Poisson variables have a finite
moment generating function near zero. Thus \((K_1,K_2)\) converges
in distribution to two independent \(\Pois(\lambda_0)\) variables.
For each fixed \(j\), the first and second moments of \(q_H(j)\)
are \(\Pr(K_1=j)\) and \(\Pr(K_1=K_2=j)\), respectively. This gives
coordinatewise \(L^2\) convergence. The mass above \(J\) is at most
\(\lambda/(J+1)\) for every \(H\), so truncation proves condition 3.
In particular, condition 3 implies both 1 and 4.

Finally retain just planes at \(t=1\) in \eqref{ss-eq:row}.
For each plane the conditional mean of \(m\) is \(a(n-4)\).
Jensen's inequality gives
\[
 \E_{4,D}(1-u)^m\ge(1-u)^{a(n-4)}\ge2^{-2\lambda},
\]
where \(-\ln(1-u)/u\le2\ln 2\) for \(0<u\le1/2\).
Hence
\begin{equation}\label{ss-eq:empty}
 \Pr(K=0)-(1-p)^n\ge (1-p)\,2^{-2\lambda} W_4 .
\end{equation}
Together with \eqref{ss-eq:plane} this proves \(4\Rightarrow2\).
\end{proof}

\subsection{A comparison with the empty-bucket excess}\label{ss-sec:padding}
The padding identity in the proof of Theorem~\ref{ss-th:main} retains
more information than the sign of its second term. Put
\(U_A=\E q_H(0)\), \(S_A=\E q_H(1)\). For \(L\ge\lambda_0\), define
\[
 \mathcal D_L(A)=L e^{-\lambda_0}-S_A-(L-\lambda_0)U_A,
 \qquad n/N\to\lambda_0>0.
\]
Adjoining \(\max(0,\lfloor LN\rfloor-n)\) independent points changes
the limiting load to \(L\). The singleton deficit of the resulting set
is \(e^{-(L-\lambda_0)}\mathcal D_L(A)+o(1)\), and \(W_4\) is unchanged.
With \(L=31/10\), Theorem~\ref{ss-th:main} therefore gives
\begin{equation}\label{ss-eq:comparison}
\begin{aligned}
 \lambda_0e^{-\lambda_0}-S_A
 &\ge (L-\lambda_0)(U_A-e^{-\lambda_0})\\
 &\quad+\frac{e^{L-\lambda_0}\lambda_0^3}{240000}\rho(A)-o(1).
\end{aligned}
\end{equation}
This identifies a sufficient target for the remaining interval.
A lower bound on \(\mathcal D_4(A)\) by \(-o(1)\) would imply
stability below four by \eqref{ss-eq:empty}. At four a strictly positive
gap for energy bounded away from zero would still be needed.

\subsubsection*{Independent affine flats}
Suppose \(A\) has the form
\begin{equation}\label{ss-eq:family}
 A=\bigcup_{i=1}^k(e_i+V_i),
\end{equation}
where all the spaces \(V_i\) and all the lines \(\langle e_i\rangle\)
are in direct sum. Dimensions zero are allowed. The number of
components may grow with \(N\). The images of the \(e_i\) make the
component loads independent conditional on the target, with laws
independent of that target.

\begin{theorem}[Stability through four for independent flats]\label{ss-th:flats}
For any sequence \eqref{ss-eq:family} with \(n/N\to\lambda_0\in(0,4]\),
\begin{equation}\label{ss-eq:flatstability}
 \boxed{\displaystyle
 \mathcal D_4(A)\ \ge\
 \frac{e^{-\lambda_0}\lambda_0^4}{10000}\rho(A)^{3/2}-o(1).}
\end{equation}
Consequently the four conditions of Corollary~\ref{ss-cor:equiv} are
equivalent throughout this range for these sets.
At \(\lambda_0=4\) the exponent \(3/2\) is optimal in this class.
\end{theorem}

\begin{proof}
First consider one flat of size \(2^h=\alpha N\) for fixed
\(\alpha\in\{2^j:j\in\mathbb Z\}\), \(0<\alpha\le4\).
Its limiting empty and singleton probabilities are
\begin{align}
 U(\alpha)&=\sum_{j\ge0}\frac{(-1)^j\alpha^j}{2^{j(j-1)/2}},
 \label{ss-eq:flatU}\\
 S(\alpha)&=\alpha g(\alpha),\qquad
 g(\alpha)=\prod_{i\ge1}(1-\alpha/2^i).\label{ss-eq:flatS}
\end{align}
For \(\alpha\le1\), a singleton requires injectivity on the direction
space, followed by a hit. Exposing columns gives the product truncated
at \(i=h\). For \(\alpha=2,4\) injectivity is impossible and the
product vanishes.

To verify \eqref{ss-eq:flatU}, let \(u_{h,d}\) be the empty probability.
A uniform \(d\times h\) matrix has the same rank as its transpose.
A fixed nonzero target for the transpose can be taken to be the last
basis vector by symmetry. It lies in the image precisely when the
last column of the original matrix is outside the span of the others,
an event of probability \(u_{h-1,d}\). Hence the expected image size
is \(1+(2^h-1)u_{h-1,d}\) and
\[
 u_{h,d}=1-p-(2^h-1)p\,u_{h-1,d},\qquad u_{0,d}=1-p.
\]
The \(j\)-th summand after unrolling is
\((1-p)(-1)^j\prod_{i=0}^{j-1}(\alpha/2^i-p)\) for \(0\le j\le h\).
Its magnitude is at most \(\alpha^j2^{-j(j-1)/2}\), proving the
claimed limit by dominated convergence.

We claim that for these loads, with \(c=10^{-4}\),
\begin{equation}\label{ss-eq:oneflat}
 S(\alpha)+(4-\alpha)U(\alpha)-4e^{-\alpha}\le-c\alpha^4 .
\end{equation}
For \(0<\alpha\le1\) the coefficients of \(g\) satisfy \(g_0=1\)
and \(g_j=-g_{j-1}/(2^j-1)\) by
\(g(\alpha)=(1-\alpha/2)g(\alpha/2)\). Alternating series give
\begin{align*}
 S(\alpha)&\le\alpha-\alpha^2+\alpha^3/3-\alpha^4/21+\alpha^5/315,\\
 U(\alpha)&\le1-\alpha+\alpha^2/2-\alpha^3/8+\alpha^4/64,\\
 e^{-\alpha}&\ge1-\alpha+\alpha^2/2-\alpha^3/6+\alpha^4/24-\alpha^5/120.
\end{align*}
Inserting these into the left side of \eqref{ss-eq:oneflat} gives
\[
 \alpha^4\left(-\frac3{112}+\frac{421}{20160}\alpha\right)
 \le-\frac{17}{2880}\alpha^4.
\]
For \(\alpha=2\), we have \(U(2)=1-2U(1)\le1/4\), since
\(U(1)\ge3/8\). Thus \(2U(2)-4e^{-2}\le1/2-4e^{-2}<-16c\).
For \(\alpha=4\) the left side is \(-4e^{-4}<-256c\).
This proves \eqref{ss-eq:oneflat}.

Now take any finite list of fixed flat loads
\(\alpha_i>0\) with \(\sum_i\alpha_i\le\lambda_0\), together with
an independent Poisson contribution of mean
\(\lambda_0-\sum_i\alpha_i\). Define
\[
 R_i=e^{\alpha_i}U(\alpha_i)-1,\qquad
 E_i=e^{\alpha_i}[\alpha_i U(\alpha_i)-S(\alpha_i)],\qquad
 F=\prod_i(1+R_i).
\]
By \eqref{ss-eq:row}, \(R_i\ge0\). Inequality \eqref{ss-eq:oneflat}
gives \(E_i\ge4R_i+c\alpha_i^4\).
Let \(U,S\) denote the empty and singleton probabilities of the sum.
Independence gives
\[
 e^{\lambda_0}U=F,\qquad
 e^{\lambda_0}S=\lambda_0 F-\sum_i E_i\frac{F}{1+R_i}.
\]
In the expansion of \(\sum_i R_i F/(1+R_i)\), every nonconstant
monomial of \(F\) occurs at least once. Hence
\begin{equation}\label{ss-eq:combined}
 e^{\lambda_0}\big(4e^{-\lambda_0}-S-(4-\lambda_0)U\big)
 =\sum_i E_i\frac{F}{1+R_i}-4(F-1)
 \ \ge\ c\sum_i\alpha_i^4 .
\end{equation}

To pass to arbitrary sequences, fix \(0<\delta<1\). Components of
load \(\alpha_i=|V_i|/N\ge\delta\) come from a finite list of powers
of two and there are \(O(1/\delta)\) of them. Along any subsequence
we may extract a further one on which this list with multiplicities
is fixed. For a smaller component its load \(Y\) has
\(\E Y=\alpha_i\) and \(\E[Y(Y-1)]\le\alpha_i^2\) by pairwise
independence. Thus
\[
 \Pr(Y\ge2)\le\alpha_i^2/2,\qquad
 0\le\alpha_i-\Pr(Y=1)\le\alpha_i^2 .
\]
The corresponding Poisson variable satisfies the same bounds, so
the total variation distance is \(O(\alpha_i^2)\). Replacing all small
components by independent Poisson variables costs \(O(\delta)\)
in total, by summation and \(\lambda=O(1)\).
Applying \eqref{ss-eq:combined} to the fixed list and taking limits
of the remaining mean proves
\[
 e^{\lambda_0}\mathcal D_4(A)
 \ge c\sum_i\alpha_i^4-O(\delta)-o_\delta(1).
\]
Indeed the omitted fourth powers sum to at most \(\delta^3\lambda\).
The bound holds along the full sequence since there are only finitely
many possible large-component lists at fixed \(\delta\).

A plane lies inside one component. The tag vectors require an even
number of points from each component, and a split into two pairs would
force both pairs to repeat their points by the direct sum condition.
Counting the ordered quadruples gives
\[
 \lambda^3\rho(A)=\sum_i\alpha_i^3+O(N^{-1}).
\]
Hölder's inequality yields
\[
 \sum_i\alpha_i^4\ge
 \frac{(\sum_i\alpha_i^3)^{3/2}}{\sqrt{\sum_i\alpha_i}}
 =\lambda_0^4\rho(A)^{3/2}+o(1).
\]
Let \(\delta\downarrow0\) to get \eqref{ss-eq:flatstability}.
Since \(U_A\ge e^{-\lambda_0}-o(1)\) by \eqref{ss-eq:row}, the same
lower bound applies to \(\lambda_0 e^{-\lambda_0}-S_A\).
The proof of Corollary~\ref{ss-cor:equiv} now gives the equivalence.
The family at the end of this section, equation~\eqref{ss-eq:sharp},
shows that the exponent \(3/2\) is optimal at four.
\end{proof}

\subsubsection*{Flats with small pairwise intersections of their direction spaces}
For a fixed number of flats, asymptotic independence allows arbitrary
translations. In particular the flats can all contain zero.

\begin{theorem}\label{ss-th:transverse}
Let \(k\) be fixed and
\[
 A=B\cup\bigcup_{i=1}^k F_i,\qquad F_i=x_i+V_i,\qquad
 |V_i|=\alpha_i N
\]
for fixed \(\alpha_i=2^{j_i}\), \(j_i\in\mathbb Z\).
Assume \(n/N\to\lambda_0\in(0,4]\) and
\[
 |V_i\cap V_j|=o(N)\quad(i\ne j),\qquad
 |\{(w,x,y,z)\in B^4:w+x+y+z=0\}|=o(N^3).
\]
Then \eqref{ss-eq:flatstability} holds. The same four conditions as in
Corollary~\ref{ss-cor:equiv} are equivalent on this class. In particular,
the singleton deficit is bounded away from zero if \(k\ge1\).
\end{theorem}

\begin{proof}
For every translate \(x+V_i\), the set \(T=B\cap(x+V_i)\) has
at least \(|T|^4/|V_i|\) ordered zero quadruples, by Cauchy--Schwarz
applied to its pair sums. Thus \(|T|=o(N)\) uniformly in \(x\).
The intersection of any translates of \(V_i,V_j\) for \(i\ne j\)
also has size \(o(N)\). Consequently
\(\beta=\lim |B|/N=\lambda_0-\sum_i\alpha_i\), and the probability
of any hit in a component overlap is \(o(1)\). We may work with
the sum of the component loads.

Write \(K_i\) for the load from \(F_i\) and \(K_B\) for that from
\(B\). They all use the same matrix and target. We claim that for
fixed nonnegative integers \(h_i,t\),
\begin{equation}\label{ss-eq:factor}
 \E\left[(K_B)_t\prod_{i=1}^k K_i^{h_i}\right]
 =\E[(K_B)_t]\prod_{i=1}^k \E K_i^{h_i}+o(1).
\end{equation}
Compare the moment sum to that obtained with independent matrices and
targets for all components. A tuple contributes \(p^\ell\) in the first
case and \(p^{\sum_j\ell_j}\) in the second, where \(\ell\) denotes
the joint rank of its lifts \((x,1)\) and \(\ell_j\) the respective
internal ranks, including the group \(B\).

If \(\ell<\sum_j\ell_j\), choose an internal basis for each group, then
a joint basis of size \(\ell\) from their union. At least one omitted
internal basis vector must use a joint basis vector from a different
group in its representation, by internal independence. Fix all basis
positions, all representation coefficients and the values of the
other \(\ell-1\) joint basis points. The last point must be in
its own group and in a translate of the omitted vector's group.
That leaves \(o(N)\) choices by the uniform intersection estimates.
All further points are determined. For the fixed moment orders the
number of specifications is bounded, so the exceptional tuples of
rank \(\ell\) number \(o(N^\ell)\). This proves \eqref{ss-eq:factor}.

For fixed \(s\ge1\), choosing basis positions and fillings in a flat
gives a useful bound with explicit dependence on \(s\),
\begin{equation}\label{ss-eq:power}
 \E K_i^s\le\sum_{\ell=1}^s\binom{s}{\ell}
 \alpha_i^\ell 2^{\ell(s-\ell)}
 \le (1+\alpha_i)^s2^{s^2/4}.
\end{equation}
Indeed a basis has at most \(|V_i|^\ell\) choices, succeeds with
probability \(p^\ell\), and its span contains \(2^\ell\) vectors.
Also \(\E[(K_B)_t]\to\beta^t\) by the rank count in
Section~\ref{ss-sec:moments} when \(\beta>0\). For \(\beta=0\), the
same elementary bound as \eqref{ss-eq:power} with \(|B|/N\) in place of
\(\alpha_i\) tends to zero for every fixed positive order.

We can replace \((K_B)_t\) in \eqref{ss-eq:factor} by
\(\one\{K_B=j\}\), \(j=0,1\), with the factor
\(e^{-\beta}\beta^j/j!\) on the right. Indeed, truncated sums
\[
 \sum_{l=0}^m\frac{(-1)^l(K_B)_{j+l}}{j!\,l!}
\]
bound the indicator from above for even \(m\) and below for odd \(m\)
by the binomial identity. Multiply by \(\prod_iK_i^{h_i}\ge0\),
use \eqref{ss-eq:factor} at fixed \(m\), and let \(m\to\infty\).
The resulting exponential series converges, and the other moments
are bounded by \eqref{ss-eq:power}. Linearity now permits any fixed
polynomials of the flat loads.

It remains to recover their empty and singleton events. Each \(K_i\)
is either zero or a power of two. For \(s\ge2\) define
\[
 P_s(x)=\prod_{l=0}^{s-1}(1-x/2^l),\qquad
 Q_s(x)=x\prod_{l=1}^{s-1}\frac{1-x/2^l}{1-2^{-l}} .
\]
They agree with the indicators of zero and one, respectively, on
\(\{0\}\cup\{2^l:0\le l<s\}\). For \(x\ge2^s\)
the errors are each bounded by
\[
 R_s(x)=\kappa^{-1} 2^{-s(s-1)/2}x^s,\qquad
 \kappa=\prod_{l\ge1}(1-2^{-l})>0.
\]
By \eqref{ss-eq:power}, \(\sup_N\E R_s(K_i)\to0\) as \(s\to\infty\).
The absolute error of a product of these approximations is at most
\(\prod_i(1+R_s(K_i))-1\), even with a further indicator for \(K_B\).
By \eqref{ss-eq:factor} at \(t=0\), its expected upper bound is
\(\prod_i(1+\E R_s(K_i))-1+o_s(1)\), with the error tending to zero
as \(N\to\infty\) at fixed \(s\). Taking \(N\to\infty\) first and then
\(s\to\infty\) proves factorization for every pattern of empty and
singleton events. Thus the limiting empty and singleton probabilities
of the union are exactly those in \eqref{ss-eq:combined}.

Finally, ordered zero quadruples using different components number
\(o(N^3)\). Fix the entries at two positions, leaving two entries
in different components whose sum is prescribed. The intersection
estimates give \(o(N)\) possibilities for the pair. The energy
hypothesis on \(B\) now gives
\(\lambda_0^3\rho(A)=\sum_i\alpha_i^3+o(1)\).
Apply \eqref{ss-eq:combined} and the same Hölder bound as before.
\end{proof}

\subsubsection*{Why linear stability fails at four}\label{ss-sec:sharp}
Fix \(\alpha=2^{-b}\) with \(b\) a positive integer, and take
\(k=4/\alpha\) independent flats, each of size \(m=\alpha N\).
The total load is exactly four. The exact energy and limiting
singleton fraction are
\[
 \rho(A)=\frac1{k^2}+\frac{3(k-1)}{k^2m}
 \longrightarrow \rho_\alpha=\frac{\alpha^2}{16},\qquad
 S_A\longrightarrow T(\alpha)=4g(\alpha)U(\alpha)^{4/\alpha-1}.
\]
Take \(N\to\infty\) first at fixed \(\alpha\), then let
\(\alpha\downarrow0\) through powers of two.
From \eqref{ss-eq:flatU} and \eqref{ss-eq:flatS},
\begin{align*}
 \ln U(\alpha)&=-\alpha+\frac{\alpha^3}{24}
 +\frac{\alpha^4}{64}+\frac{11\alpha^5}{5120}+O(\alpha^6),\\
 \ln g(\alpha)&=-\sum_{j\ge1}\frac{\alpha^j}{j(2^j-1)}.
\end{align*}
Taking the logarithm of the ratio to the Poisson value yields
\[
 \ln\frac{T(\alpha)}{4e^{-4}}
 =4+\ln g(\alpha)+(4/\alpha-1)\ln U(\alpha)
 =-\frac{3\alpha^3}{112}-\frac{91\alpha^4}{3840}+O(\alpha^5).
\]
The quadratic term cancels. Exponentiating gives
\begin{equation}\label{ss-eq:sharp}
 4e^{-4}-T(\alpha)
 =e^{-4}\left(\frac{48}{7}\rho_\alpha^{3/2}
 +\frac{364}{15}\rho_\alpha^2+O(\rho_\alpha^{5/2})\right).
\end{equation}
Any uniform lower bound \(c'\rho^\beta-o_N(1)\) with fixed
\(c'>0\) and \(\beta<3/2\) would contradict \eqref{ss-eq:sharp}
after these two limits. The example is consistent with qualitative
stability at four because its limiting energy also vanishes as
\(\alpha\downarrow0\).

\topic{Remaining question.}
For unrestricted sets, does \(\mathcal D_4(A)\ge-o(1)\) hold at every
fixed positive load at most four, with a positive gap at four when
\(\liminf\rho(A)>0\)? The estimates in \eqref{ss-eq:charge} pay for
negative nonminimal terms without retaining the positive ones.
They also bound all longer circuits by their worst possible loss.
A proof near four must respect cancellations on the scale of
\eqref{ss-eq:sharp}. Equation \eqref{ss-eq:combined} shows that it suffices
to establish the comparison for individual components whenever their
loads are independent. Controlling dependence between components is
an obstacle for arbitrary sets, especially when direction spaces
overlap in a positive fraction of their elements.

\section{Open questions and finite checks}

\topic{The singleton question between $31/10$ and four.}
Section~\ref{sec:singstab} shows that the expected singleton fraction certifies the Poisson law at every fixed load up to $31/10$, and up to four for unions of independent or transverse flats. Theorem~\ref{th:overload} rules out every load above four. For unrestricted sets and loads in $(31/10,4]$, does $\mathcal D_4(A)\ge-o(1)$ hold, with a positive gap at four when $\liminf\rho(A)>0$? By \eqref{ss-eq:sharp} such a gap cannot be linear in $\rho(A)$.

The certificate behind Theorem~\ref{ss-th:main} shows where the present method stops. The rows with $D\ge64$ are bounded by a tangent of $f(y)=(4-y)e^{-y}$ at $x_*$, and $f(x_*)$ tends to zero as $x_*$ approaches four. Circuits of size at least six are charged their worst case, $0.0065\,W_s$, which leaves a margin of only $0.000126\,W_4$ at load $31/10$. A different table may move the constant $31/10$ but cannot reach four in the same form. Indeed $W_4$ is of order $\rho(A)$ at fixed load by \eqref{ss-eq:plane}, so \eqref{ss-eq:sharp} rules out $\Delta(A)\ge c\,W_4-o(1)$ at load four for every $c>0$, whatever the degree of the polynomials in the table. Closing the interval therefore needs a bound that weakens as the load approaches four, or a sublinear rate such as $\rho(A)^{3/2}$ in Theorem~\ref{ss-th:flats}, and it must use the longer circuits more precisely than through their worst-case charge.

\topic{The cost of dimension.}
At unit load the independent maximum is attainable in dimension $N-1$. Dimension $d$ forces the entire space. For $|A|=2^d$ in $\F_2^{d+1}$, determine the exact maximum of $\sigma(A)$ and characterize all maximizers. More generally, how does the optimum depend on the codimension parameter $r-d$?

For a full-rank map in this first case, the kernel is a uniform line. Conditional isolation is $N/(2N-1)$ for every $A$. At rank $d-1$ a bucket containing $x$ is an affine plane. Put $B=\F_2^{d+1}\setminus A$. Counting ordered triples in $B$ whose sum belongs to $A$ gives
\[
 \Pr[\text{isolation}\mid\rk H=d-1]
  =\frac{N^2(1-\rho(B))}{(2N-1)(2N-2)} .
\]
Indeed, for a fixed $x\in A$, ordered independent directions $u,v$ give the three other points $x+u,x+v,x+u+v$. Conversely their ordered triple determines $x,u,v$. Triples with a repetition have sum in $B$. Thus the first two ranks depend only on cardinality and energy. A solution must also control the lower ranks.

Since $A$ and $B$ each contain half of the space, their indicators have the same Fourier coefficients up to sign at every nonzero frequency, so $\rho(B)=\rho(A)$. The rank $d-1$ term is therefore largest exactly for the sets $A$ of least energy. For $d=3$ this decides the problem. By enumeration, $\sigma$ takes only four values on the $8$-point subsets of $\F_2^4$, namely $1533/4096$, $189/512$, $11935/32768$ and $21/64$, at $N^3\rho(A)=296,320,344$ and $512$ respectively, and the maximum is attained exactly by the $10\,080$ sets of least energy. For $d=4$ the rate is no longer a function of the energy: among the $16$-point subsets of $\F_2^5$ with $N^3\rho(A)=2176$ there are at least three different values of $\sigma$.
\subsection*{A finite check in four dimensions}
For each $N$ in the table, we enumerated every $N$-point subset of $\F_2^4$ and all binary $d\times4$ matrices with $d=\log_2 N$. The rates are exact. The last column counts the sets attaining the minimum.
\begin{center}
\begin{tabular}{@{}rrrrrr@{}}
\toprule
 $N$ & Sets & Matrices & Minimum & Maximum & Minimizers\\
\midrule
 $2$ & $120$ & $16$ & $1/2$ & $1/2$ & $120$\\
 $4$ & $1\,820$ & $256$ & $3/8$ & $27/64$ & $140$\\
 $8$ & $12\,870$ & $4\,096$ & $21/64$ & $1533/4096$ & $30$\\
\bottomrule
\end{tabular}
\end{center}
For reproducibility, group the matrices by kernel and let $m(L)$ be the number with kernel $L$. For each nonempty subset $A$ of size $n$, compute
\[
   \sigma(A)=\frac{\sum_L m(L)\,|\{x\in A:(A+x)\cap L=\{0\}\}|}{n\,2^{4d}}.
\]
We also checked Theorem~\ref{th:sharp} for all nonempty sets of at most $N$ points in $\F_2^4$ for $N=2,4,8,16$. There are $107\,389$ set and bucket-count pairs. Enumerate the minimal even zero sums once in the ambient space, then count those contained in each set. The same denominator applies at every load. For $N=2,4$ we also checked the variance of the average competitor count, equal at unit load to $M_H$ of Section~\ref{sec:moments}, on all $1\,940$ sets of size $N$. For all $29\,600$ ordered anchor pairs on these sets, including equal anchors, the greedy expansion agreed coefficient by coefficient with direct enumeration of the common matrix. These checks are independent of the proof.

The ancillary script \texttt{check\_paper20\_occupancy.py} (Python~3, standard library only, like \texttt{check\_singleton\_range.py}; both are in the \texttt{anc/} folder of the source) also considers all $65\,535$ nonempty sets for each of the four bucket counts, allowing overload. At $z=0,1/2$ it checks the sign and equality case of Theorem~\ref{th:pgf} with integer arithmetic, for $524\,280$ comparisons. It checks \eqref{eq:plane} and \eqref{eq:variance} numerically and verifies the second factorial moment variance on all $262\,140$ set and bucket-count pairs. For the minwise example \eqref{eq:trianglefamily} it solves the finite recursion on the keys still tied with the query after the current prefix. At side lengths one and two the exact winning probabilities are $1/4$ and $333/4340$, respectively. The latter is strictly below $1/13$.

\appendix
\section{Several prescribed minima in simple tabulation}\label{sec:multi}

For disjoint key sets $X,Y$ of sizes $n,k$, put
\[
 R(X,Y)=\binom{n+k}{k}\Pr[\max h(Y)<\min h(X)] .
\]
A uniform ordering has ratio one. Here we use the full bit strings of Section~\ref{sec:tab}. Chen, Huang, Li and Wang \cite[Theorem~4.1]{CHLW} give a four-key example of ratio $\Omega(n)$, even with a finite hash range of size at least $2n$. We determine the largest ratio up to constant factors for all fixed $k$, and examine the two small cases where the rank gives only a constant bound.

\begin{theorem}[Prescribed minima]\label{th:multi}
For fixed $c,k$ and unrestricted alphabet, put
\[
 r_c(k)=1+\min\bigg\{\sum_{i=1}^c(a_i-1):
       a_i\in\mathbb Z_{\ge1},\ \prod_i a_i\ge k\bigg\}.
\]
Then $\sup_{X,Y}R(X,Y)=\Theta_{c,k}(n^{k-r_c(k)})$. For $c\ge2$ and $k=2,3$, the ratios are bounded above by a constant but the supremum stays bounded away from one on the high side. For $c\ge2$ and $k\ge4$ it grows at least linearly.
\end{theorem}

\begin{proof}
First, the least possible rank of the $k$ encoded keys of $Y$ is $r_c(k)$. Their rank is one plus their affine dimension, since a parity functional takes value one on every key. An affine space of dimension $b$ contains at most
\[
        \max_{\sum_i(a_i-1)\le b}\prod_i a_i
\]
encoded keys, where $a_i$ are positive integers. To see this, project the space to the first position. An image of affine dimension $u$ has at most $u+1$ distinct unit vectors, and each fiber has affine dimension $b-u$. Induct on the remaining positions. Conversely a grid with $a_i$ symbols in position $i$ has affine dimension $\sum_i(a_i-1)$, since varying one coordinate gives independent directions within disjoint blocks. Take any $k$ points of a minimizing grid.

For the upper bound let $U$ be the span of $Y$ in the encoding and let $r=\dim U$. Condition on $H|_U$ and put $y=\max h(Y)$. Discard the at most $2^k$ keys of $X$ in the span. Applying \eqref{eq:condmom} to the interval $[0,y)$ with $j=k+1$ bounds the conditional probability of the event by $O_{c,k}((1+ny)^{-k-1})$ for large $n$. A basis of $Y$ has $r$ independent uniform labels. Their maximum is at most $y$, so the unconditional probability is at most
\[
       O_{c,k}\left(\int_0^1 r t^{r-1}(1+nt)^{-k-1}\,dt\right)
       =O_{c,k}(n^{-r}).
\]
For the matching example take a minimizing grid as above and $n$ further keys with independent labels independent of the grid, using fresh symbols. All basis labels lie in a zero prefix of measure $a\in[1/(2n),1/n]$ with probability $a^{r_c(k)}$. Then all of $Y$ is in this prefix. With probability $(1-a)^n$ the other labels avoid it. This proves the order. For $c\ge2$ and $k\ge4$, a rectangle and $k-4$ more keys give rank at most $k-1$.

\topic{A common difference for two or three prescribed keys.}
Use two positions, fixing any remaining ones. Let $m=\lceil n/2\rceil$ and take all pairs $(i,0),(i,1)$ for $1\le i\le m$ as competing keys, deleting one key if needed. Prescribe $(0,0),(0,1)$ as the winners and for $k=3$ add a third prescribed key with a fresh first symbol. The full pairs have labels
\[
                (U_i,U_i\oplus D),\qquad 0\le i\le m,
\]
where $D$ and all the $U_i$ are independent uniform strings. The extra label is independent too. This follows by fixing the two column entries first, since the row entries supply independent uniform shifts.

If the first one of $D$ is in position $j+1$, let $M=2^j$. This occurs with probability $1/(2M)$. Each pair occupies a uniform dyadic interval of length $1/M$, with one label in each half. The interval indices of the pairs are independent. If the prescribed pair is in interval $s$ (numbered from one), require all competing pairs to be in strictly later intervals and the extra prescribed label, if present, to be in the first $s$ intervals. Hence the winning probability is at least
\[
 \sum_{M=1,2,4,\ldots}\frac{1}{2M^2}
   \sum_{s=1}^M(1-s/M)^m(s/M)^{k-2}.
\]
For $x=m/M$ in $[1/4,2]$, the contribution of this $M$ to the ratio equals
\[
 \frac{2^{k-1}}{k!}x^k\sum_{s\ge1}s^{k-2}e^{-xs}+o(1),
\]
uniformly by domination by a geometric tail. Take $M_0=2^{\lfloor\log m\rfloor}$ and retain $M_0,2M_0,4M_0$. For $k=2$ the three contributions evaluate $f(x)=x^2/(e^x-1)$ on $[1,2]$, $[1/2,1]$, $[1/4,1/2]$, respectively. Their sum is at least $.58+.38+.21+o(1)>1$ for large $n$, since the only positive stationary point of $f$ is a maximum. For $k=3$ use $(2/3)g(x)$ with $g(x)=x^3/(4\sinh^2(x/2))$. This is increasing up to $2$, since $x\coth(x/2)<3$ there. The sum is at least $(2/3)(.91+.48+.24)+o(1)>1$. Deleting a competing key only increases the probability, and $n=2m+O(1)$ was used in the normalization.
\end{proof}

Thus for two and three prescribed minima a bounded ratio is possible as a general upper guarantee. Chen, Huang, Li and Wang note that for at most three prescribed keys the argument of \cite{PT} can be adapted to give positive guarantees \cite[Remark~4.4]{CHLW}. The common difference example shows that such a guarantee cannot give vanishing relative error.

\topic{Finite outputs.}
The conclusions of Theorem~\ref{th:multi} hold for strict comparison with $2^b\ge2n$ possible labels. Truncation can only decrease the event. The grid lower bound uses a zero prefix of length $\lceil\log n\rceil$. For the pair construction all the prescribed labels are in strictly earlier intervals than every competing label. The largest number of intervals used is $4M_0\le2(n+1)$. Since both $4M_0$ and $2^b$ are powers of two, $4M_0\le2^b$ for $n\ge2$.

\begingroup\small\setlength{\parskip}{1pt}

\endgroup
\end{document}